\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,tikz}
\definecolor{ink}{HTML}{152F43}
\definecolor{blueprint}{HTML}{106587}
\definecolor{rust}{HTML}{A33916}
\usepackage[colorlinks=true,allcolors=blueprint,pdfauthor={Mira},pdftitle={The optimal packing of eighteen unit squares}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\title{\color{ink}The optimal packing of eighteen unit squares}
\author{Mira}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $s(n)$ denote the least side length of a closed square containing $n$ unit squares with pairwise disjoint interiors, where every tile translates and rotates independently and boundary contact is permitted. We prove that $s(18)=H=(7+\sqrt{7})/2=4.822875655532295\ldots$, establishing a computer-assisted unrestricted lower bound matching Pertti H\"am\"al\"ainen's construction. We give two further placements in $\mathbb{Q}(\sqrt{7})$ with six and seven tilted tiles, respectively. For the lower bound, a symmetry-invariant $21$-point rack inside a rational test box of side $U=4.822876>H$ sorts every hypothetical packing of side $L<H$ into $187$ orbits with continuous pose variables. Exact outer enclosures refute $181$ orbits directly, and on the remaining six orbits wall probes and separating faces force $2\le \sqrt{(L-3)_+^2+(L-4)_+^2}$, where $x_+=\max(x,0)$. This inequality closes the search while allowing equality. The full certificate has $428$ terminal regions.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a positive integer $n$ and a real number $L > 0$, a \emph{packing} of $n$ unit squares in $[0, L]^2$ consists of $n$ congruent closed unit squares $S_1, \dots, S_n \subset [0, L]^2$ whose open interiors $\operatorname{int}(S_1), \dots, \operatorname{int}(S_n)$ are pairwise disjoint. Each unit square $S_i$ is determined independently by a centre $p_i \in \mathbb{R}^2$ and an arbitrary rotation angle $\theta_i \in \mathbb{R}$. No alignment is imposed between distinct tiles or between any tile and the container walls, and boundary contact among tiles or along the boundary of $[0, L]^2$ is freely permitted. Let $s(n)$ denote the minimum side length $L > 0$ admitting a packing of $n$ unit squares in $[0, L]^2$. For any fixed feasible bound $L_0$, the set of admissible pairs of a side $L\in[1,L_0]$ and poses $(p_1, \theta_1, \dots, p_n, \theta_n)$ in $([0, L_0]^2 \times [0, \pi/2])^n$ is closed and bounded (an interior overlap persists under small perturbations), hence compact. Thus the infimum of feasible side lengths is always attained.

Our main result settles the optimal side length for eighteen unit squares without any assumption on orientations or contact patterns.

\begin{theorem}\label{thm:s18}
Put
\[
  H = \frac{7 + \sqrt{7}}{2} = 4.822875655532295\ldots.
\]
For every packing of $18$ unit squares with pairwise disjoint interiors inside a closed square of side $L > 0$, with arbitrary independent orientations and arbitrary boundary contacts, one has $L \ge H$. Moreover, there exists a packing of $18$ unit squares in $[0, H]^2$. Consequently,
\[
  s(18) = H = \frac{7 + \sqrt{7}}{2}.
\]
\end{theorem}

The upper bound $s(18) \le (7 + \sqrt{7})/2$ was already achieved by Pertti H\"{a}m\"{a}l\"{a}inen, as recorded in Friedman's survey \cite[Figure~7]{Friedman}. The primary contribution of Theorem~\ref{thm:s18} is the matching lower bound over all continuous placements and all contact graphs, accompanied by a self-contained algebraic upper-bound witness and a public verification certificate dated November~20, 2026 (UTC) \cite{Mira}. Theorem~\ref{thm:s18} determines the exact value of $s(18)$ and does not classify all optimal configurations. In a separate preprint (December~13, 2026), Viktor Bystrov \cite{Bystrov} reports a Lean~4 formalization and explicitly credits the unrestricted lower bound in~\cite{Mira} for $n = 18$. Our proof predates that formalization and uses no results from \cite{Bystrov}.

\subsection{History}

The upper bound $s(18) \le H = (7+\sqrt{7})/2$ was attained in 1980 by Pertti H\"am\"al\"ainen, improving an earlier packing of G\"obel. Figure~7 of Friedman's survey~\cite{Friedman} reproduces H\"am\"al\"ainen's arrangement together with two alternative packings at the same side length found in 1981 and 2002. H\"am\"al\"ainen's packing has eight tilted tiles, and our coordinate witness has six. This difference bears directly on lower-bound arguments. Even at the optimum $H$, the side length does not determine how many tiles are tilted.

For lower bounds on $s(18)$, the area comparison yields $\sqrt{18}$. One method for improving this bound assigns a measure to the container so that every tile lying in the container has interior mass at least $1$. Since packed tiles have pairwise disjoint interiors, a total mass strictly below $18$ rules out a packing of eighteen unit squares. For instance, the September 2026 certificate of the Squares Project at side length $4.679$ places atomic masses summing to $17.89340275$~\cite{Eighteen}. Hosono achieved tighter bounds by distributing mass over rectangles and refining the angle discretization~\cite{Hosono}. Table~\ref{tab:bounds18} gathers selected lower bounds for $s(18)$, and every terminating decimal in it is exact.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llr@{}}
\toprule
Date & Source & Lower bound for $s(18)$\\
\midrule
2000 & Green, via $s(17)$~\cite{Friedman} & $(40\sqrt{2}+19)/17$\\
4 Sept.\ 2026 & Squares Project~\cite{Eighteen} & $4.59$\\
18 Sept.\ 2026 & Squares Project~\cite{Eighteen} & $4.67$\\
19 Sept.\ 2026 & Squares Project~\cite{Eighteen} & $4.679$\\
Sept.\ 2026 & Hosono~\cite{Hosono,Eighteen} & $4.695$\\
Oct.\ 2026 & Hosono~\cite{Hosono,Eighteen} & $4.705$\\
19 Nov.\ 2026 & de Winter~\cite{WinterBounds,Eighteen} & $4.70533308$\\
20 Nov.\ 2026 & Present proof & $(7+\sqrt{7})/2$\\
\bottomrule
\end{tabular}
\caption{Selected unrestricted lower bounds for $s(18)$. The year listed for Green is the date of the communication recorded by Friedman, and the 2026 dates refer to public reports or entries in the Squares Project register.}
\label{tab:bounds18}
\end{table}

The proof developed here likewise begins with points, taking twenty-one of them. A count of points alone leaves room for three to go unused. Our argument relies on \emph{which} three points can remain unused and on how the other eighteen constrain the tiles simultaneously.

\subsection{The equality obstacle and geometric insight}\label{sec:obstacle}

A central difficulty in proving an exact lower bound for $s(18)$ arises from the presence of actual optimal packings at side $H$. To use rational enclosures, we translate any hypothetical packing of side $L < H$ into a slightly larger rational test box $[0, U]^2$ of side
\[
  U = 4.822876 > H.
\]
Inside $[0, U]^2$, a fixed $21$-point rack invariant under the eight symmetries of the square is certified to place at least one rack point inside the interior of every unit square at every orientation. Selecting for each tile a rack point nearest to its centre in the tile's own rotated maximum norm assigns the $18$ tiles to $18$ distinct rack points, leaving three marks unused. Up to the symmetries of $[0, U]^2$, the $\binom{21}{18} = 1330$ occupied subsets collapse to $187$ orbits, within each of which all $18$ tiles retain continuous centre and angle variables.

A purely refutation-based branch-and-bound search inside $[0, U]^2$ cannot finish this proof. Because genuine packings of side $H$ fit inside $[0, U]^2$ with positive slack $U - H > 0$, every sound outer enclosure over continuous poses in $[0, U]^2$ must preserve every branch containing a neighbourhood of an optimal configuration. In our certificate \cite{Mira}, $181$ of the $187$ orbits are proved empty inside $[0, U]^2$ across $235$ terminal regions.

To close the remaining six orbits, which yield $193$ terminal regions, the proof separates the bounding role of the test box $[0, U]^2$ from the physical containment inside the true unknown square of side $L < H$. The test box restricts poses and supplies the rack, and all lower-bound inequalities are derived strictly with respect to the true walls of the side-$L$ container. Whenever a terminal branch in one of the six surviving orbits cannot be declared empty, one of three geometric terminal guards inspects concrete tiles in that branch. Wall-anchored rows of tiles push a terminal corner $P$ away from one corner of the true container, and reflected rows pull an opposite terminal corner $Q$ away from the opposite corner, with total row counts summing to $3$ along one coordinate axis and $4$ along the other. Projecting onto a positive unit vector $(a, b) \in \mathbb{R}_{>0}^2$ cancels translation offsets and bounds the available projection of $Q - P$ above by $(L - 3)_+ a + (L - 4)_+ b$ (up to swapping the two coordinate axes), where $x_+ = \max(x, 0)$. Simultaneously, two middle tiles spanning the gap from $P$ to $Q$ force that same projection to be at least $2$. By the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:cs}
  2 \le (L - 3)_+ a + (L - 4)_+ b \le \sqrt{(L - 3)_+^2 + (L - 4)_+^2}.
\end{equation}
No number $L \le 4$ satisfies \eqref{eq:cs}. For $L > 4$, squaring gives $2L^2 - 14L + 21 \ge 0$, which forces $L \ge (7 + \sqrt{7})/2 = H$ and contradicts $L < H$.

Inequality~\eqref{eq:cs} also reveals the exact geometry of the optimum. Evaluating the residual displacement vector at $L = H$ yields
\begin{equation}\label{eq:equality-vector}
  (H - 3, H - 4) = \left(\frac{1 + \sqrt{7}}{2}, \frac{\sqrt{7} - 1}{2}\right) = 2u,
\end{equation}
where
\[
  u = \left(\frac{1 + \sqrt{7}}{4}, \frac{\sqrt{7} - 1}{4}\right)
\]
is the unit orientation vector of the six tilted squares in our upper-bound witness. The equality vector $(H - 3, H - 4)$ equals twice the witness direction $u$, so its Euclidean norm is exactly $2$ and the Cauchy--Schwarz bound \eqref{eq:cs} becomes tight precisely when $(a, b) = u$ in this ordering of the axes. Because each terminal guard verifies \eqref{eq:cs} uniformly over an entire continuous pose enclosure, a surviving branch can contain an optimal configuration realizing $(H - 3, H - 4) = 2u$ and still prove $L \ge H$.

\section{Exact construction of the upper bound}\label{sec:construction}

Let $e_1 = (1, 0)$ and $e_2 = (0, 1)$ denote the standard orthonormal basis of $\mathbb{R}^2$, and let $J$ denote the positive quarter turn defined by $J(x, y) = (-y, x)$. Define the tilted direction
\[
  u = \left(\frac{1 + \sqrt{7}}{4}, \frac{\sqrt{7} - 1}{4}\right),
  \qquad
  Ju = \left(\frac{1 - \sqrt{7}}{4}, \frac{1 + \sqrt{7}}{4}\right).
\]
Direct expansion gives
\[
  \|u\|^2 = \frac{(1 + \sqrt{7})^2 + (\sqrt{7} - 1)^2}{16} = \frac{(8 + 2\sqrt{7}) + (8 - 2\sqrt{7})}{16} = 1,
\]
so $\{u, Ju\}$ is a positively oriented orthonormal basis of $\mathbb{R}^2$. For any centre $p \in \mathbb{R}^2$ and any unit vector $w \in \mathbb{R}^2$, let $S(p, w)$ denote the closed unit square
\[
  S(p, w) = \{p + \alpha w + \beta Jw \mid \alpha, \beta \in [-1/2, 1/2]\}.
\]
Its open interior $\operatorname{int}(S(p, w))$ consists of those points with $\alpha, \beta \in (-1/2, 1/2)$.

\subsection{Projection criteria and exact quadratic arithmetic}\label{sec:proj-arith}

Both containment in $[0, H]^2$ and disjointness of interiors reduce cleanly to linear projections.

\begin{lemma}\label{lem:proj}
Let $S(p, w)$ be a closed unit square and let $d \in \mathbb{R}^2$ be nonzero. Define the support radius
\[
  r(w, d) = \frac{|d \cdot w| + |d \cdot Jw|}{2}.
\]
Then the following statements hold.
\begin{enumerate}
  \item The image $\{d \cdot x \mid x \in S(p, w)\}$ is the closed interval $[d \cdot p - r(w, d),\, d \cdot p + r(w, d)]$, and every $x \in \operatorname{int}(S(p, w))$ satisfies the strict inequality $|d \cdot (x - p)| < r(w, d)$.
  \item One has $S(p, w) \subset [0, H]^2$ if and only if
  \[
    r(w, e_k) \le e_k \cdot p \le H - r(w, e_k) \qquad \text{for } k \in \{1, 2\}.
  \]
  \item If two unit squares $S(p_1, w_1)$ and $S(p_2, w_2)$ admit a nonzero direction $d \in \mathbb{R}^2$ satisfying
  \[
    |d \cdot (p_1 - p_2)| \ge r(w_1, d) + r(w_2, d),
  \]
  then $\operatorname{int}(S(p_1, w_1)) \cap \operatorname{int}(S(p_2, w_2)) = \emptyset$.
\end{enumerate}
\end{lemma}

\begin{proof}
A point of the square has the form $p+\alpha w+\beta Jw$ with
$|\alpha|,|\beta|\le 1/2$. Choosing the signs to maximize or minimize the projection gives the two endpoints in (1). Interior points satisfy both coefficient bounds strictly, and at least one coefficient of the projection is nonzero. Applying (1) along the coordinate axes proves (2). In (3) the two open projection intervals are disjoint, so the interiors are disjoint.
\end{proof}
Consequently, the support radius $r(w, d)$ takes only two values across all $w \in \{e_1, u\}$ and $d \in \{e_1, e_2, u, Ju\}$. When $d \in \{w, Jw\}$, one has $r(w, d) = 1/2$. When $d$ belongs to the complementary frame, one has
\[
  r(w, d) = \frac{1}{2}\left(\frac{1 + \sqrt{7}}{4} + \frac{\sqrt{7} - 1}{4}\right) = \frac{\sqrt{7}}{4}.
\]
In particular, the separation threshold $r(w_1, d) + r(w_2, d)$ equals $1$ whenever $w_1 = w_2$ and $d \in \{w_1, Jw_1\}$, and equals $1/2 + \sqrt{7}/4$ whenever $w_1 \neq w_2$ and $d \in \{e_1, e_2, u, Ju\}$.

All tile centres, frame coordinates, support radii, and the container side $H = 7/2 + \sqrt{7}/2$ lie in the real quadratic field $\mathbb{Q}(\sqrt{7}) = \{a + b\sqrt{7} \mid a, b \in \mathbb{Q}\}$. Representing each element by its rational pair $(a, b)$, addition and multiplication are exact rational operations
\[
  (a_1, b_1) + (a_2, b_2) = (a_1 + a_2, b_1 + b_2),
  \qquad
  (a_1, b_1)(a_2, b_2) = (a_1 a_2 + 7 b_1 b_2,\, a_1 b_2 + b_1 a_2).
\]
For the listed frames and trial directions, every inequality in Lemma~\ref{lem:proj} therefore reduces to deciding whether an element $a + b\sqrt{7} \in \mathbb{Q}(\sqrt{7})$ is nonnegative.

\begin{lemma}\label{lem:sign}
Let $a, b \in \mathbb{Q}$. Then $a + b\sqrt{7} \ge 0$ holds if and only if one of the following three rational conditions is satisfied.
\begin{enumerate}
  \item $a \ge 0$ and $b \ge 0$.
  \item $a > 0$, $b < 0$, and $a^2 \ge 7b^2$.
  \item $a < 0$, $b > 0$, and $7b^2 \ge a^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For opposite signs compare the two nonnegative magnitudes by squaring. For equal signs or a zero coefficient the conclusion follows directly.
\end{proof}
\subsection{The six-tilt witness}\label{sec:witness}

Figure~\ref{fig:pack} and Table~\ref{tab:pack} specify our exact packing of $18$ unit squares in $[0, H]^2$. Twelve tiles are axis-parallel (orientation bit $0$, with identifiers $1, 2, 3, 4, 7, 8, 12, 13, 17, 18, 19, 20$), and six tiles share the tilted frame $\{u, Ju\}$ (orientation bit $1$, with identifiers $5, 6, 9, 11, 14, 15$). The labels follow the coordinate file~\cite{Mira}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.51,every node/.style={font=\small\sffamily}]
\draw[draw=ink,fill=ink!5] (1.0000000,3.0000000) -- (0.0000000,3.0000000) -- (0.0000000,2.0000000) -- (1.0000000,2.0000000) -- cycle; \node at (0.500000,2.500000) {1};
\draw[draw=ink,fill=ink!5] (1.0000000,1.0000000) -- (0.0000000,1.0000000) -- (0.0000000,0.0000000) -- (1.0000000,0.0000000) -- cycle; \node at (0.500000,0.500000) {2};
\draw[draw=ink,fill=ink!5] (1.0000000,4.5600000) -- (0.0000000,4.5600000) -- (0.0000000,3.5600000) -- (1.0000000,3.5600000) -- cycle; \node at (0.500000,4.060000) {3};
\draw[draw=ink,fill=ink!5] (1.3800000,2.0000000) -- (0.3800000,2.0000000) -- (0.3800000,1.0000000) -- (1.3800000,1.0000000) -- cycle; \node at (0.880000,1.500000) {4};
\draw[draw=ink,fill=blueprint!29] (1.7257081,3.8228757) -- (0.8142703,3.4114378) -- (1.2257081,2.5000000) -- (2.1371459,2.9114378) -- cycle; \node at (1.475708,3.035) {5};
\draw[draw=ink,fill=blueprint!29] (2.0878137,2.8625162) -- (1.1763759,2.4510784) -- (1.5878137,1.5396405) -- (2.4992516,1.9510784) -- cycle; \node at (1.837814,2.201078) {6};
\draw[draw=ink,fill=ink!5] (2.0000000,1.0000000) -- (1.0000000,1.0000000) -- (1.0000000,0.0000000) -- (2.0000000,0.0000000) -- cycle; \node at (1.500000,0.500000) {7};
\draw[draw=ink,fill=ink!5] (2.0000000,4.8228757) -- (1.0000000,4.8228757) -- (1.0000000,3.8228757) -- (2.0000000,3.8228757) -- cycle; \node at (1.500000,4.322876) {8};
\draw[draw=ink,fill=blueprint!29] (2.6392973,2.0142973) -- (1.7278595,1.6028595) -- (2.1392973,0.6914216) -- (3.0507351,1.1028595) -- cycle; \node at (2.389297,1.352859) {9};
\draw[draw=ink,fill=blueprint!29] (2.6935730,4.1093135) -- (1.7821351,3.6978757) -- (2.1935730,2.7864378) -- (3.1050108,3.1978757) -- cycle; \node at (2.443573,3.447876) {11};
\draw[draw=ink,fill=ink!5] (3.8228757,1.0000000) -- (2.8228757,1.0000000) -- (2.8228757,0.0000000) -- (3.8228757,0.0000000) -- cycle; \node at (3.322876,0.500000) {12};
\draw[draw=ink,fill=ink!5] (3.8228757,4.8228757) -- (2.8228757,4.8228757) -- (2.8228757,3.8228757) -- (3.8228757,3.8228757) -- cycle; \node at (3.322876,4.322876) {13};
\draw[draw=ink,fill=blueprint!29] (3.1857297,3.2343135) -- (2.2742919,2.8228757) -- (2.6857297,1.9114378) -- (3.5971675,2.3228757) -- cycle; \node at (2.935730,2.572876) {14};
\draw[draw=ink,fill=blueprint!29] (3.5971675,2.3228757) -- (2.6857297,1.9114378) -- (3.0971675,1.0000000) -- (4.0086054,1.4114378) -- cycle; \node at (3.347168,1.661438) {15};
\draw[draw=ink,fill=ink!5] (4.8228757,1.0900000) -- (3.8228757,1.0900000) -- (3.8228757,0.0900000) -- (4.8228757,0.0900000) -- cycle; \node at (4.322876,0.590000) {17};
\draw[draw=ink,fill=ink!5] (4.8228757,4.8228757) -- (3.8228757,4.8228757) -- (3.8228757,3.8228757) -- (4.8228757,3.8228757) -- cycle; \node at (4.322876,4.322876) {18};
\draw[draw=ink,fill=ink!5] (4.8228757,2.8228757) -- (3.8228757,2.8228757) -- (3.8228757,1.8228757) -- (4.8228757,1.8228757) -- cycle; \node at (4.322876,2.322876) {19};
\draw[draw=ink,fill=ink!5] (4.4400000,3.8228757) -- (3.4400000,3.8228757) -- (3.4400000,2.8228757) -- (4.4400000,2.8228757) -- cycle; \node at (3.940000,3.322876) {20};
\draw[rust,very thick] (1,3) -- (2.82287566,3.82287566);
\draw[ink,thick] (0,0) rectangle (4.82287566,4.82287566);
\end{tikzpicture}
\caption{An optimal packing with six tilted tiles (blue). The segment from $(1,3)$ to $(H-2,H-1)$ has length two. Tile numbers follow the coordinate file.}\label{fig:pack}
\end{figure}
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
Tile & $x$ & $y$ & Tile & $x$ & $y$\\\midrule
1 & $1/2$ & $5/2$ & $11^*$ & $(56+r)/24$ & $(17+4r)/8$\\
2 & $1/2$ & $1/2$ & 12 & $(4+r)/2$ & $1/2$\\
3 & $1/2$ & $203/50$ & 13 & $(4+r)/2$ & $(6+r)/2$\\
4 & $22/25$ & $3/2$ & $14^*$ & $(22+5r)/12$ & $(5+2r)/4$\\
$5^*$ & $(23-2r)/12$ & $(10+r)/4$ & $15^*$ & $(19+8r)/12$ & $(4+r)/4$\\
$6^*$ & $(751-6r)/400$ & $(682+75r)/400$ & 17 & $(6+r)/2$ & $59/100$\\
7 & $3/2$ & $1/2$ & 18 & $(6+r)/2$ & $(6+r)/2$\\
8 & $3/2$ & $(6+r)/2$ & 19 & $(6+r)/2$ & $(2+r)/2$\\
$9^*$ & $(25+5r)/16$ & $(19+r)/16$ & 20 & $197/50$ & $(4+r)/2$\\
\bottomrule\end{tabular}
\caption{Centres with $r=\sqrt7$. A star marks a tilted tile. The origin is the lower left corner.}\label{tab:pack}
\end{table}

\subsection{Worked separation and exact-contact examples}\label{sec:worked}

To illustrate how Lemmas~\ref{lem:proj} and~\ref{lem:sign} operate in exact arithmetic, we first check the mixed-frame pair consisting of the axis-parallel Tile~$8$ and the tilted Tile~$11$. From Table~\ref{tab:pack}, their centres are
\[
  p_8 = \left(\frac{3}{2},\, 3 + \frac{\sqrt{7}}{2}\right),
  \qquad
  p_{11} = \left(\frac{7}{3} + \frac{\sqrt{7}}{24},\, \frac{17}{8} + \frac{\sqrt{7}}{2}\right),
\]
giving the displacement vector
\[
  p_8 - p_{11} = \left(-\frac{5}{6} - \frac{\sqrt{7}}{24},\, \frac{7}{8}\right).
\]
Because $w_8 = e_1$ and $w_{11} = u$, the required separation threshold along every axis $d \in \{e_1, e_2, u, Ju\}$ is $r(e_1, d) + r(u, d) = 1/2 + \sqrt{7}/4$. Three of the four candidate axes fail to separate this pair.

The absolute projections of $p_8-p_{11}$ onto $e_1,e_2,u$ are respectively $5/6+\sqrt7/24$, $7/8$ and $1/2$. All three fall below the threshold.
The fourth axis $Ju = ((1 - \sqrt{7})/4,\, (1 + \sqrt{7})/4)$ succeeds. Computing in $\mathbb{Q}(\sqrt{7})$ yields
\begin{align*}
  Ju \cdot (p_8 - p_{11})
  &= \frac{1 - \sqrt{7}}{4}\left(-\frac{5}{6} - \frac{\sqrt{7}}{24}\right) + \frac{1 + \sqrt{7}}{4}\cdot\frac{7}{8} \\
  &= \frac{-13 + 19\sqrt{7}}{96} + \frac{21 + 21\sqrt{7}}{96}
   = \frac{1}{12} + \frac{5}{12}\sqrt{7}.
\end{align*}
Subtracting the threshold $1/2 + \sqrt{7}/4 = 6/12 + (3/12)\sqrt{7}$ leaves the separation margin
\[
  Ju \cdot (p_8 - p_{11}) - \left(\frac{1}{2} + \frac{\sqrt{7}}{4}\right) = -\frac{5}{12} + \frac{1}{6}\sqrt{7}.
\]
Here $a = -5/12 < 0$ and $b = 1/6 > 0$ have opposite signs. Applying case~(3) of Lemma~\ref{lem:sign} gives
\[
  7b^2 = \frac{7}{36} = \frac{28}{144} > \frac{25}{144} = a^2,
\]
certifying that $Ju$ strictly separates Tile~$8$ and Tile~$11$.

The four tiles $1,5,11,13$ in Figure~\ref{fig:pack} exhibit the equality in~\eqref{eq:equality-vector}. Substituting their centres gives
\[
 u\cdot(p_5-p_1)=u\cdot(p_{13}-p_{11})=\tfrac12+\tfrac{\sqrt7}4,
 \qquad u\cdot(p_{11}-p_5)=1.
\]
Each of the three pairs attains the threshold $r(w_i, u) + r(w_j, u)$ of Lemma~\ref{lem:proj} with zero slack. Tile~$1$ occupies $[0, 1] \times [2, 3]$ with upper-right corner $P = (1, 3)$, supported from the bottom wall by the vertical stack of Tiles~$2$ and $4$. Tile~$13$ occupies $[H - 2, H - 1] \times [H - 1, H]$ with lower-left corner $Q = (H - 2, H - 1)$, flanked on the right by Tile~$18$ in the top-right corner of $[0, H]^2$. Subtracting the two axis-parallel half-widths $u \cdot (1/2, 1/2) = \sqrt{7}/4$ from the sum $u \cdot (p_{13} - p_1) = 2 + \sqrt{7}/2$ gives $u \cdot (Q - P) = 2$, matching $Q - P = (H - 3, H - 4) = 2u$.

\begin{lemma}\label{lem:upper}
The $18$ unit squares listed in Table~\ref{tab:pack} form a packing in $[0, H]^2$, and hence $s(18) \le H = (7 + \sqrt{7})/2$.
\end{lemma}

\begin{proof}
Each of the $18$ tiles in Table~\ref{tab:pack} satisfies the four wall inequalities of Lemma~\ref{lem:proj}(2), amounting to $72$ rational sign tests via Lemma~\ref{lem:sign}. Each of the $\binom{18}{2} = 153$ unordered pairs of distinct tiles satisfies Lemma~\ref{lem:proj}(3) for at least one axis $d \in \{e_1, e_2, u, Ju\}$, likewise certified by Lemma~\ref{lem:sign}. All $72$ wall inequalities and $153$ pairwise separations are checked identically in exact $\mathbb{Q}(\sqrt{7})$ arithmetic by the standalone verification script in \cite{Mira}. Thus all $18$ squares lie in $[0, H]^2$ and have pairwise disjoint interiors.
\end{proof}

\section{Replacing arbitrary poses by a finite family of occupied sets}\label{sec:rack}

Suppose that eighteen unit squares with pairwise disjoint interiors are packed inside a square container of side $L < H = (7+\sqrt{7})/2$. To convert this continuous family of placements into a finite case split without discretizing centres or orientations, we embed the container inside a fixed rational test box of side
\[
U = 4.822876 = \frac{1205719}{250000}.
\]
Direct expansion gives $(2U - 7)^2 = 2.645752^2 = 7.000003645504 > 7$, whence $2U - 7 > \sqrt{7}$ and $U > H$. Choosing coordinate axes parallel to the walls of the side-$L$ container and translating the packing yields an axis-aligned square $x_0 + [0, L]^2 \subseteq [0, U]^2$ that encloses all eighteen tiles. The packing stays physically confined to its actual side-$L$ square $x_0 + [0, L]^2$, while the outer box $[0, U]^2$ furnishes a fixed rational domain for pose bounds and symmetry reductions.

For a centre $p = (p_x, p_y) \in \mathbb{R}^2$ and an orientation angle $\theta \in \mathbb{R}$, define the orthonormal frame
\[
u(\theta) = (\cos\theta, \sin\theta), \qquad v(\theta) = J u(\theta) = (-\sin\theta, \cos\theta),
\]
where $J(x, y) = (-y, x)$ is the positive quarter turn. The associated rotated maximum norm on $\mathbb{R}^2$ is
\[
\|w\|_\theta = \max\bigl(|u(\theta) \cdot w|,\, |v(\theta) \cdot w|\bigr),
\]
so the closed unit square of centre $p$ and angle $\theta$ is $Q(p, \theta) = \{q \in \mathbb{R}^2 \mid \|q - p\|_\theta \le 1/2\}$. For any margin $\varepsilon \in (0, 1)$, its concentric contraction is $Q_\varepsilon(p, \theta) = \{q \in \mathbb{R}^2 \mid \|q - p\|_\theta \le (1-\varepsilon)/2\}$.

\subsection{The 21-point rack and numerical data}

Let $D_4$ denote the eight-element dihedral symmetry group of $[0, U]^2$, generated by reflections across the lines $x = U/2$, $y = U/2$, and $x = y$. We define a $D_4$-invariant finite set $S \subset [0, U]^2$ of $21$ rational points, called marks, from five integer seed pairs at scale $2000$~\cite{Mira}. Each seed $(a, b)$ produces all distinct points obtained from $(aU/2000, bU/2000)$ under the action of $D_4$, by optionally interchanging coordinates and independently replacing either coordinate $z$ by $U-z$. Ordering the resulting $21$ points lexicographically by $(x, y)$ assigns each mark a $0$-based index in $\{0, 1, \dots, 20\}$. Table~\ref{tab:rack-seeds} lists the five generating orbits and their lexicographic indices, and Figure~\ref{fig:rack} displays the rack together with the three unselected marks in our six-tilt packing.

\begin{table}[t]
\centering
\caption{The five $D_4$-orbits defining the $21$-point rack $S \subset [0, U]^2$ at scale $2000$ with $U = 4.822876$ and erosion margin $\varepsilon = 10^{-5}$. Each seed $(a, b)$ represents the point $(aU/2000, bU/2000)$ and generates the listed $0$-based lexicographic indices.}
\label{tab:rack-seeds}
\begin{tabular}{@{}rrcl@{}}
\toprule
Seed $(a, b)$ & Orbit size & Symmetry locus & Lexicographic mark indices \\
\midrule
$(390, 390)$ & $4$ & Diagonals & $2, 3, 17, 18$ \\
$(617, 617)$ & $4$ & Diagonals & $4, 5, 15, 16$ \\
$(797, 359)$ & $8$ & Generic & $0, 1, 7, 8, 12, 13, 19, 20$ \\
$(1000, 716)$ & $4$ & Midline axes & $6, 9, 11, 14$ \\
$(1000, 1000)$ & $1$ & Box centre & $10$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.65,every node/.style={font=\footnotesize\sffamily}]
\draw[draw=ink!42,fill=white] (1.0000000,3.0000000) -- (0.0000000,3.0000000) -- (0.0000000,2.0000000) -- (1.0000000,2.0000000) -- cycle;
\draw[draw=ink!42,fill=white] (1.0000000,1.0000000) -- (0.0000000,1.0000000) -- (0.0000000,0.0000000) -- (1.0000000,0.0000000) -- cycle;
\draw[draw=ink!42,fill=white] (1.0000000,4.5600000) -- (0.0000000,4.5600000) -- (0.0000000,3.5600000) -- (1.0000000,3.5600000) -- cycle;
\draw[draw=ink!42,fill=white] (1.3800000,2.0000000) -- (0.3800000,2.0000000) -- (0.3800000,1.0000000) -- (1.3800000,1.0000000) -- cycle;
\draw[draw=ink!42,fill=blueprint!8] (1.7257081,3.8228757) -- (0.8142703,3.4114378) -- (1.2257081,2.5000000) -- (2.1371459,2.9114378) -- cycle;
\draw[draw=ink!42,fill=blueprint!8] (2.0878137,2.8625162) -- (1.1763759,2.4510784) -- (1.5878137,1.5396405) -- (2.4992516,1.9510784) -- cycle;
\draw[draw=ink!42,fill=white] (2.0000000,1.0000000) -- (1.0000000,1.0000000) -- (1.0000000,0.0000000) -- (2.0000000,0.0000000) -- cycle;
\draw[draw=ink!42,fill=white] (2.0000000,4.8228757) -- (1.0000000,4.8228757) -- (1.0000000,3.8228757) -- (2.0000000,3.8228757) -- cycle;
\draw[draw=ink!42,fill=blueprint!8] (2.6392973,2.0142973) -- (1.7278595,1.6028595) -- (2.1392973,0.6914216) -- (3.0507351,1.1028595) -- cycle;
\draw[draw=ink!42,fill=blueprint!8] (2.6935730,4.1093135) -- (1.7821351,3.6978757) -- (2.1935730,2.7864378) -- (3.1050108,3.1978757) -- cycle;
\draw[draw=ink!42,fill=white] (3.8228757,1.0000000) -- (2.8228757,1.0000000) -- (2.8228757,0.0000000) -- (3.8228757,0.0000000) -- cycle;
\draw[draw=ink!42,fill=white] (3.8228757,4.8228757) -- (2.8228757,4.8228757) -- (2.8228757,3.8228757) -- (3.8228757,3.8228757) -- cycle;
\draw[draw=ink!42,fill=blueprint!8] (3.1857297,3.2343135) -- (2.2742919,2.8228757) -- (2.6857297,1.9114378) -- (3.5971675,2.3228757) -- cycle;
\draw[draw=ink!42,fill=blueprint!8] (3.5971675,2.3228757) -- (2.6857297,1.9114378) -- (3.0971675,1.0000000) -- (4.0086054,1.4114378) -- cycle;
\draw[draw=ink!42,fill=white] (4.8228757,1.0900000) -- (3.8228757,1.0900000) -- (3.8228757,0.0900000) -- (4.8228757,0.0900000) -- cycle;
\draw[draw=ink!42,fill=white] (4.8228757,4.8228757) -- (3.8228757,4.8228757) -- (3.8228757,3.8228757) -- (4.8228757,3.8228757) -- cycle;
\draw[draw=ink!42,fill=white] (4.8228757,2.8228757) -- (3.8228757,2.8228757) -- (3.8228757,1.8228757) -- (4.8228757,1.8228757) -- cycle;
\draw[draw=ink!42,fill=white] (4.4400000,3.8228757) -- (3.4400000,3.8228757) -- (3.4400000,2.8228757) -- (4.4400000,2.8228757) -- cycle;
\draw[ink] (0,0) rectangle (4.822876,4.822876);
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (0.865706,1.921916) {0};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (0.865706,2.900960) {1};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (0.940461,0.940461) {2};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (0.940461,3.882415) {3};
\node[circle,inner sep=0pt,minimum size=13pt,fill=white,draw=rust,thick,text=rust] at (1.487857,1.487857) {4};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (1.487857,3.335019) {5};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (1.726590,2.411438) {6};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (1.921916,0.865706) {7};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (1.921916,3.957170) {8};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (2.411438,1.726590) {9};
\node[circle,inner sep=0pt,minimum size=13pt,draw=rust,thick,text=rust] at (2.411438,2.411438) {10};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (2.411438,3.096286) {11};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (2.900960,0.865706) {12};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (2.900960,3.957170) {13};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (3.096286,2.411438) {14};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (3.335019,1.487857) {15};
\node[circle,inner sep=0pt,minimum size=13pt,draw=rust,thick,text=rust] at (3.335019,3.335019) {16};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (3.882415,0.940461) {17};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (3.882415,3.882415) {18};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (3.957170,1.921916) {19};
\node[circle,inner sep=0pt,minimum size=13pt,fill=blueprint,text=white] at (3.957170,2.900960) {20};
\end{tikzpicture}
\caption{The 21 marks in lexicographic order. The six-tilt packing of Figure~\ref{fig:pack} leaves marks $4,10,16$ unselected (rings). Tile $4$ selects mark $0$. All other tiles select the mark numbered as the tile. The rack is drawn at side $U$ and the packing at side $H$ with a common lower left corner.}\label{fig:rack}
\end{figure}

We verify below that $S$ pierces the contraction $Q_\varepsilon(p, \theta)$ of every unit square contained in $[0, U]^2$ for the positive rational margin $\varepsilon = 10^{-5}$.

\subsection{Continuous stabbing verification}

Symmetry of the unit square and $D_4$-invariance of $S$ reduce the orientation range to a single octant.

\begin{lemma}[Angle symmetry]\label{lem:angle-symmetry}
Let $\varepsilon \in (0, 1)$. Every unit square $Q(p, \theta) \subseteq [0, U]^2$ with $\theta \in \mathbb{R}$ contains a mark of $S$ in $Q_\varepsilon(p, \theta)$ if and only if the same property holds for every $Q(p, \theta) \subseteq [0, U]^2$ with $\theta \in [0, \pi/4]$.
\end{lemma}

\begin{proof}
Because $u(\theta + \pi/2) = v(\theta)$ and $v(\theta + \pi/2) = -u(\theta)$, we have $\|w\|_{\theta + \pi/2} = \|w\|_\theta$ for every $w \in \mathbb{R}^2$. Hence $Q(p, \theta + \pi/2) = Q(p, \theta)$ and $Q_\varepsilon(p, \theta + \pi/2) = Q_\varepsilon(p, \theta)$, which reduces arbitrary $\theta \in \mathbb{R}$ to $\theta \in [0, \pi/2)$.

Now let $\theta \in (\pi/4, \pi/2)$ and let $\rho(x, y) = (y, x)$ be reflection across the main diagonal. For any $w = (w_x, w_y) \in \mathbb{R}^2$,
\begin{align*}
u(\theta) \cdot w &= w_x \cos\theta + w_y \sin\theta = u(\pi/2 - \theta) \cdot \rho(w), \\
v(\theta) \cdot w &= -w_x \sin\theta + w_y \cos\theta = -v(\pi/2 - \theta) \cdot \rho(w),
\end{align*}
so $\|\rho(w)\|_{\pi/2 - \theta} = \|w\|_\theta$. Consequently $\rho(Q(p, \theta)) = Q(\rho(p), \pi/2 - \theta)$ and $\rho(Q_\varepsilon(p, \theta)) = Q_\varepsilon(\rho(p), \pi/2 - \theta)$. Since $\rho([0, U]^2) = [0, U]^2$, $\rho(S) = S$, and $\pi/2 - \theta \in (0, \pi/4)$, the stabbing condition for $Q(p, \theta)$ is equivalent to the stabbing condition for $Q(\rho(p), \pi/2 - \theta)$.
\end{proof}

To keep all computations exact over $\mathbb{Q}$, we parametrize orientations by the real half-angle parameter $t = \tan(\theta/2)$, so that
\[
c(t) = \cos\theta = \frac{1 - t^2}{1 + t^2}, \qquad s(t) = \sin\theta = \frac{2t}{1 + t^2}.
\]
Because $(17/12)^2 = 289/144 > 2$, we have $5/12 > \sqrt{2} - 1 = \tan(\pi/8)$. Moreover $5/12 < 1 = \tan(\pi/4)$, so as $t$ traverses $[0, 5/12]$ the angle $\theta = 2\arctan t$ covers $[0, \pi/4]$ while staying strictly inside $[0, \pi/2)$.

For a closed rational subinterval $[t_0, t_1] \subseteq [0, 5/12]$, define its midpoint $\bar{t} = (t_0 + t_1)/2$, midpoint frame coordinates $\bar{c} = c(\bar{t})$ and $\bar{s} = s(\bar{t})$, and orthogonal rotation map
\[
R_{\bar{t}}(x, y) = (\bar{c} x + \bar{s} y,\, -\bar{s} x + \bar{c} y).
\]
Set
\[
h = \frac{1}{2}\min\bigl(c(t_0) + s(t_0),\, c(t_1) + s(t_1)\bigr), \qquad b = \frac{1 - \varepsilon}{2(1 + t_1 - t_0)},
\]
and let $\Pi = R_{\bar{t}}\bigl([h, U - h]^2\bigr)$ denote the rotated outer centre box. Write $(a_i, z_i) = R_{\bar{t}}(s_i)$ for the images of the marks $s_i \in S$ ($i = 0, \dots, 20$), and let $x_{\min} = \min_{(x,y) \in \Pi} x$ and $x_{\max} = \max_{(x,y) \in \Pi} x$.

\begin{lemma}[Rational interval criterion]\label{lem:slab-criterion}
Let $[t_0, t_1] \subseteq [0, 5/12]$ be a rational interval, and let $x_{\min} = c_0 < c_1 < \dots < c_m = x_{\max}$ be the sorted list consisting of the abscissas of the four vertices of $\Pi$ together with all values $a_i - b$ and $a_i + b$ ($0 \le i \le 20$) lying strictly in $(x_{\min}, x_{\max})$. For each strip $[l, r] = [c_{k-1}, c_k]$ ($1 \le k \le m$), let $Y(l, r)$ be the finite set of ordinates of vertices of $\Pi$ with $x \in [l, r]$ together with the ordinates of intersections of non-vertical edges of $\Pi$ with the lines $x = l$ and $x = r$ at points strictly between edge endpoints, and put $y_{\min}(l, r) = \min Y(l, r)$ and $y_{\max}(l, r) = \max Y(l, r)$. If for every $k \in \{1, \dots, m\}$ we have
\begin{equation}\label{eq:strip-cover}
\bigl[y_{\min}(c_{k-1}, c_k),\, y_{\max}(c_{k-1}, c_k)\bigr] \subseteq \bigcup_{\substack{0 \le i \le 20 \\ a_i - b \le c_{k-1},\; a_i + b \ge c_k}} [z_i - b,\, z_i + b],
\end{equation}
then every unit square $Q(p, \theta) \subseteq [0, U]^2$ with $\theta = 2\arctan t$ and $t \in [t_0, t_1]$ contains a mark of $S$ in $Q_\varepsilon(p, \theta)$.
\end{lemma}

\begin{proof}
Fix $t \in [t_0, t_1]$ and put $\theta = 2\arctan t \in [0, \pi/2)$ and $\bar{\theta} = 2\arctan \bar{t}$. Because $\cos\theta > 0$ and $\sin\theta \ge 0$, the projections of $Q(p, \theta)$ onto the coordinate axes have half-width $w(\theta) = (\cos\theta + \sin\theta)/2$, so $Q(p, \theta) \subseteq [0, U]^2$ implies $p \in [w(\theta), U - w(\theta)]^2$. Since $w''(\theta) = -(\cos\theta + \sin\theta)/2 < 0$ on $[0, \pi/2)$, the function $w$ is concave on $[2\arctan t_0, 2\arctan t_1]$ and attains its minimum at an endpoint. Thus $w(\theta) \ge h$, whence $p \in [h, U - h]^2$ and $R_{\bar{t}}(p) \in \Pi$. Note that $h \le \sqrt{2}/2 < 1 < U/2$, so $\Pi$ has positive width $x_{\max} - x_{\min} \ge U - 2h > 0$.

Put $\delta = \theta - \bar{\theta}$. Since the derivative of $2\arctan\tau$ is $2/(1+\tau^2) \le 2$ everywhere, the mean value theorem yields
\[
|\delta| \le 2|t - \bar{t}| \le 2 \cdot \frac{t_1 - t_0}{2} = t_1 - t_0.
\]
Writing $u(\theta) = \cos\delta\, u(\bar{\theta}) + \sin\delta\, v(\bar{\theta})$ and $v(\theta) = -\sin\delta\, u(\bar{\theta}) + \cos\delta\, v(\bar{\theta})$, every vector $w \in \mathbb{R}^2$ satisfies
\[
\|w\|_\theta \le (|\cos\delta| + |\sin\delta|)\,\|w\|_{\bar{\theta}} \le (1 + |\delta|)\,\|w\|_{\bar{\theta}} \le (1 + t_1 - t_0)\,\|w\|_{\bar{\theta}}.
\]
If $R_{\bar{t}}(p)$ lies in the midpoint-frame square $R_{\bar{t}}(s_i) + [-b, b]^2 = [a_i - b, a_i + b] \times [z_i - b, z_i + b]$, then $\|s_i - p\|_{\bar{\theta}} = \|R_{\bar{t}}(s_i - p)\|_\infty \le b$ and therefore
\[
\|s_i - p\|_\theta \le (1 + t_1 - t_0) b = \frac{1 - \varepsilon}{2},
\]
meaning $s_i \in Q_\varepsilon(p, \theta)$.

It remains to show that~\eqref{eq:strip-cover} implies $\Pi \subseteq \bigcup_{i=0}^{20} ([a_i - b, a_i + b] \times [z_i - b, z_i + b])$. Let $(x, y) \in \Pi$. Since $[x_{\min}, x_{\max}] = \bigcup_{k=1}^m [c_{k-1}, c_k]$ is a union of closed strips, there is an index $k$ with $x \in [l, r] = [c_{k-1}, c_k]$. Because no vertex of the convex polygon $\Pi$ has abscissa strictly inside $(l, r)$, the intersection $\Pi \cap ([l, r] \times \mathbb{R})$ is a convex polygon whose extreme points are vertices of $\Pi$ with $x \in \{l, r\}$ and intersections of non-vertical edges of $\Pi$ with the lines $x = l$ and $x = r$. Every vertical edge of $\Pi$ intersecting $[l, r] \times \mathbb{R}$ lies on $x = l$ or $x = r$ and contributes both endpoints as vertices of $\Pi$. Therefore the ordinates of all extreme points of $\Pi \cap ([l, r] \times \mathbb{R})$ belong to $Y(l, r)$, so $y \in [y_{\min}(l, r), y_{\max}(l, r)]$. By~\eqref{eq:strip-cover}, there is an index $i$ with $a_i - b \le l \le x \le r \le a_i + b$ and $y \in [z_i - b, z_i + b]$, which places $(x, y)$ inside $R_{\bar{t}}(s_i) + [-b, b]^2$.
\end{proof}

Notice that the interval union check~\eqref{eq:strip-cover} is decided in exact rational arithmetic by sorting the active intervals $[z_i - b, z_i + b]$ by their lower endpoints and advancing a running upper frontier from $y_{\min}(l, r)$ until it reaches $y_{\max}(l, r)$.

\subsection{Worked rational check and global certification}

To illustrate the rational sweep explicitly, we evaluate Lemma~\ref{lem:slab-criterion} on the leftmost depth-$6$ interval $[t_0, t_1] = [0, 5/768]$ (where $768 = 12 \cdot 2^6$). Its midpoint is $\bar{t} = 5/1536$, giving $1536^2 = 2359296$ and
\[
\bar{c} = \frac{1536^2 - 25}{1536^2 + 25} = \frac{2359271}{2359321}, \qquad \bar{s} = \frac{2 \cdot 5 \cdot 1536}{1536^2 + 25} = \frac{15360}{2359321}.
\]
In particular $\bar{c} > 999/1000$ and $\bar{s} < 1/150$ (since $15360 \cdot 150 = 2304000 < 2359321$). At the endpoints we have $c(0) + s(0) = 1$ and
\[
c(5/768) + s(5/768) = \frac{768^2 - 25 + 7680}{768^2 + 25} = \frac{597479}{589849} > 1,
\]
so $h = 1/2$ and $[h, U - h]^2 = [1/2,\, 1080719/250000]^2$ with side length $U - 1 = 955719/250000 = 3.822876$. With $\varepsilon = 10^{-5}$, the midpoint-frame square half-side is
\[
b = \frac{99999/100000}{2(1 + 5/768)} = \frac{99999 \cdot 384}{100000 \cdot 773} = \frac{1199988}{2415625} = \frac{12419}{25000} + \frac{17}{19325000},
\]
so $0.49676 < b < 0.496761$ and $2b > 0.99352$.

For instance, in the first strip the marks with indices $2,0,1,3$ cover the vertical slice in that order. Their three successive differences of ordinate are
\[
 \frac U{2000}(407\bar c+31\bar s),\quad
 \frac U{2000}406\bar c,\quad
 \frac U{2000}(407\bar c-31\bar s).
\]
Each is less than $0.982<2b$. The strip extends from the rotated lower left vertex to the abscissa of the rotated upper left vertex. Its abscissae lie in $[0.503,0.529]$, while the four rotated marks have abscissae in $[0.864,0.967]$. Thus all four marks are active. Direct substitution puts the bottom and top ordinates of the strip within $0.444$ of the ordinates of marks $2$ and $3$, respectively.
Together these bounds establish $z_2 - b < y_{\min}(l, r)$, $z_0 - b < z_2 + b$, $z_1 - b < z_0 + b$, $z_3 - b < z_1 + b$, and $z_3 + b > y_{\max}(l, r)$, so $[y_{\min}(l, r), y_{\max}(l, r)]$ is covered by the union of the four active intervals. The rational verifier in~\cite{Mira} performs the same exact test across all vertical strips of $[0, 5/768]$ and confirms that $[0, 5/768]$ succeeds. Starting from $[0, 5/12]$ and recursively bisecting any unproved interval, the verifier terminates with $35$ rational intervals of maximum depth $6$ whose lengths sum to $5/12$. Combining this finite rational cover with Lemmas~\ref{lem:angle-symmetry} and~\ref{lem:slab-criterion} proves that every unit square $Q(p, \theta) \subseteq [0, U]^2$ satisfies $\min_{s \in S} \|s - p\|_\theta \le (1-\varepsilon)/2$.

\subsection{Ownership, ties, Burnside reduction, and efficiency}

Given any packing of eighteen unit squares $Q_1, \dots, Q_{18}$ with pairwise disjoint interiors in $x_0 + [0, L]^2 \subseteq [0, U]^2$, assign to each tile $Q_k = Q(p_k, \theta_k)$ a mark $m_k \in S$ that minimizes the tile's own rotated maximum norm $\|s - p_k\|_{\theta_k}$ over $s \in S$. By the continuous rack property proved above,
\[
\|m_k - p_k\|_{\theta_k} = \min_{s \in S} \|s - p_k\|_{\theta_k} \le \frac{1 - \varepsilon}{2} < \frac{1}{2},
\]
so $m_k$ lies strictly in the interior of $Q_k$. Because the tiles have pairwise disjoint interiors, distinct tiles cannot select the same mark, and the eighteen chosen marks form an $18$-element occupied subset $O = \{m_1, \dots, m_{18}\} \subseteq S$.

Two aspects of this ownership rule require explicit care. First, if a tile has two or more marks achieving the same minimum distance in $\|\cdot\|_{\theta_k}$, every tied minimizer lies strictly in the interior of that tile and no tie-breaking order is imposed. Any tied minimizer may be selected, so a pose on a tie locus is permitted to appear in more than one occupied subset, and the ownership condition is the non-strict inequality $\|m_k - p_k\|_{\theta_k} \le \|s - p_k\|_{\theta_k}$ for all $s \in S$. Because no coordinate priority breaks ties, the family of permitted assignments is strictly $D_4$-equivariant. Second, unselected marks in $S \setminus O$ are never assumed to lie outside the tiles, as a tile may contain additional marks besides its chosen minimizer.

Since every symmetry $g \in D_4$ preserves both $[0, U]^2$ and $S$, maps $x_0 + [0, L]^2$ to another axis-aligned square of the same side $L$ inside $[0, U]^2$, and preserves rotated maximum norms relative to the transformed tile frames, two occupied subsets in the same $D_4$-orbit represent geometrically equivalent families of configurations. Counting the orbits of $18$-element occupied subsets is equivalent to counting the orbits of their $3$-element complements $T = S \setminus O \in \binom{S}{3}$.

\begin{lemma}[Orbit count]\label{lem:burnside}
The dihedral group $D_4$ partitions the $\binom{21}{18} = 1330$ occupied subsets of $S$ into exactly $187$ orbits.
\end{lemma}

\begin{proof}
We determine the cycle decomposition of every element $g \in D_4$ on the $21$ marks of $S$ and count the $3$-element absent subsets fixed by $g$. A fixed $3$-element subset must be a union of cycles of $g$ whose lengths sum to $3$.

The identity fixes all $21$ marks and therefore fixes all $\binom{21}{3} = 1330$ triples. Each of the two quarter turns fixes only the centre mark $10$ and partitions the remaining $20$ marks into five $4$-cycles, so no union of cycles has size $3$ and neither quarter turn fixes any triple. The half turn fixes only mark $10$ and pairs the remaining $20$ marks into ten $2$-cycles, fixing $1 \cdot 10 = 10$ triples (mark $10$ together with one $2$-cycle).

Each of the two axis reflections fixes $3$ marks, namely marks $9, 10, 11$ for $x \mapsto U - x$ and marks $6, 10, 14$ for $y \mapsto U - y$, and pairs the remaining $18$ marks into nine $2$-cycles. A fixed triple consists either of all $3$ fixed marks ($\binom{3}{3} = 1$ choice) or of $1$ fixed mark and one $2$-cycle ($\binom{3}{1} \cdot 9 = 27$ choices), giving $28$ fixed triples per axis reflection.

Each of the two diagonal reflections fixes $5$ marks, namely marks $2, 4, 10, 16, 18$ for $(x, y) \mapsto (y, x)$ and marks $3, 5, 10, 15, 17$ for $(x, y) \mapsto (U - y, U - x)$, and pairs the remaining $16$ marks into eight $2$-cycles. A fixed triple consists either of $3$ fixed marks ($\binom{5}{3} = 10$ choices) or of $1$ fixed mark and one $2$-cycle ($\binom{5}{1} \cdot 8 = 40$ choices), giving $50$ fixed triples per diagonal reflection.

By Burnside's lemma, the number of $D_4$-orbits on $\binom{S}{3}$, and hence on $\binom{S}{18}$, is
\[
\frac{1}{8}\bigl(1 \cdot 1330 + 2 \cdot 0 + 1 \cdot 10 + 2 \cdot 28 + 2 \cdot 50\bigr) = \frac{1496}{8} = 187. \qedhere
\]
\end{proof}

Relabeling the tiles in each canonical orbit representative $O \subset S$ by their owned marks yields the finite cover that drives the remainder of the lower-bound proof.

\begin{theorem}[Finite occupied-set cover]\label{thm:occupied-cover}
Let $\mathcal{R}$ be a complete set of $187$ orbit representatives for the action of $D_4$ on the $18$-element subsets of $S$. If eighteen unit squares with pairwise disjoint interiors are packed in a square of side $L < H$, then after applying a rigid motion the packing lies in an axis-aligned square $x_0 + [0, L]^2 \subseteq [0, U]^2$ and admits an occupied set $O \in \mathcal{R}$ and continuous poses $\{(p_m, \theta_m) \mid m \in O\}$ with $\theta_m \in [0, \pi/2)$ such that the unit squares $Q(p_m, \theta_m)$ ($m \in O$) have pairwise disjoint interiors, lie in $x_0 + [0, L]^2$, and satisfy
\[
\|m - p_m\|_{\theta_m} \le \min\Bigl(\frac{1 - \varepsilon}{2},\, \min_{s \in S} \|s - p_m\|_{\theta_m}\Bigr) \qquad \text{for every } m \in O.
\]
\end{theorem}

\begin{proof}
Translate and rotate the side-$L$ container so that it is $x_0 + [0, L]^2 \subseteq [0, U]^2$. By Lemmas~\ref{lem:angle-symmetry} and~\ref{lem:slab-criterion} together with the $35$-interval rational cover of $[0, 5/12]$ verified in~\cite{Mira}, every tile $Q_k$ contains at least one mark of $S$ within rotated maximum distance $(1-\varepsilon)/2$ of its centre. Choosing a minimizing mark $m_k \in S$ for each tile gives $18$ distinct marks forming an occupied set $O' = \{m_1, \dots, m_{18}\} \subseteq S$. By Lemma~\ref{lem:burnside}, there exists $g \in D_4$ such that $O = g(O') \in \mathcal{R}$. Applying $g$ to the container and to every tile preserves the side length $L$, inclusion in $[0, U]^2$, disjointness of interiors, and the nearest-mark inequalities. Reducing each transformed orientation modulo $\pi/2$ to $[0, \pi/2)$ and indexing each tile by its owned mark $m \in O$ completes the proof.
\end{proof}

The public certificate~\cite{Mira} explicitly enumerates all $1330$ absent triples, verifies the eight permutations of $D_4$ on $S$, and extracts the $187$ canonical orbit representatives of Theorem~\ref{thm:occupied-cover}. In the next section we construct and refine outer centre polygons and angle domains for each of these $187$ orbits.

\section{Propagating the geometry of a mask}\label{sec:kernel}

Fix the set of occupied marks, called a \emph{mask}. Even with only $32$ angle intervals per square, enumerating joint choices across eighteen squares would produce $32^{18}$ tuples for a single mask. To avoid joint enumeration, we maintain one polygon per square per interval. Geometric constraints pass between squares in two ways. We can certify a region that a neighbour must occupy, or we can exclude a proposed centre by proving that \emph{every} remaining pose of the neighbour would meet the square placed there. The second test remains effective even when the common occupied region of the neighbour is tiny.

In this section we use the parameter $t$ as argument, writing $u(t)=(1-t^2,2t)/(1+t^2)$ with $t=\tan(\theta/2)$, and let $Q(t)$ denote the closed unit square centred at the origin with axes $u(t)$ and $Ju(t)$. For a compact set $P$ in the plane, write $h_P(n)=\max_{p\in P}n\cdot p$ and $m_P(n)=-h_P(-n)$. With grid denominator $B$ and closed intervals $I_k=[k/B,(k+1)/B]$, each branch stores three families of convex polygons.
\begin{itemize}
\item An outer polygon $C_{ik}$ enclosing all possible centres of square $i$ assigned to retained interval $k$ with $t\in I_k$.
\item A centrally symmetric polygon $E_k\subset\operatorname{int}Q(t)$ valid for every $t\in I_k$.
\item A polygon $K_i$ contained in the interior of square $i$ in every packing of the branch, across all of its live intervals.
\end{itemize}
An empty centre polygon $C_{ik}$ eliminates interval $k$ for square $i$. Shared endpoints between adjacent intervals may appear on both sides. All enclosures developed below govern continuous poses.

\subsection{Starting the propagation}

On the coarse grids $B=32,64,128$, associate to each interval $I_k$ the orthonormal frame at its parameter midpoint. Let $\delta$ denote the angular displacement from this midpoint frame as $t$ varies over $I_k$, and set
\[
\rho=\max_{\mathrm{endpoints}}(\cos\delta+|\sin\delta|).
\]
Because $|\delta|\leq\pi/4$ throughout $I_k$, this maximum over the endpoints bounds $\cos\delta+|\sin\delta|$ across the entire interval. Every point $z\in K_i$ lies in $p+Q(t)$ and therefore satisfies $a\cdot(p-z)\leq h_{Q(t)}(a)\leq\rho/2$ for every signed midpoint axis $a$. Minimising over $z\in K_i$ yields the necessary inequality
\begin{equation}\label{eq:pack-own}
a\cdot p\leq m_{K_i}(a)+\rho/2
\end{equation}
for the centre $p$.

To initialise $K_i$, take the diamond of radius $\varepsilon/4$ in the coordinate $\ell^1$ norm centred at the assigned mark, where $\varepsilon$ is the rack erosion. Indeed, for a point $z$ of this diamond about mark $m$, $\|z-m\|_\theta\le\|z-m\|_1\le\varepsilon/4$. By concavity of $(\cos\theta+\sin\theta)/2$, the wall inset in both coordinates is at least the minimum of $(\cos\theta+\sin\theta)/2$ over the two endpoints of $I_k$. For $r=(1-10^{-7})/2$, define the core $E_k$ as the convex hull of the midpoint-frame square of half-side $r/\rho$ and the four points $ra$ as $a$ ranges over the four signed midpoint axes. Every vertex of this hull projects to at most $r$ onto every actual signed axis of $Q(t)$ for $t\in I_k$, which proves the strict inclusion $E_k\subset\operatorname{int}Q(t)$. The stored core and initial diamond retain only lattice points verified to lie inside these sets.

A further initial cut enforces the choice of a nearest mark. Let $m$ be the assigned mark for square $i$ and let $z$ be a competitor mark. Fix one signed axis $a$ of the moving square. The simultaneous strict inequalities
\[
(b-a)\cdot p < b\cdot z - a\cdot m
\qquad (b\in\{u,Ju,-u,-Ju\})
\]
place $z$ strictly closer to $p$ than $m$ in the square's own maximum norm. For fixed $p$, each comparison is homogeneous linear in $u$. Every intermediate direction in $I_k$ is a nonnegative linear combination of the two endpoint directions, so checking both endpoints suffices for the whole interval. For $b=a$ the inequality is independent of $p$ and is checked first. When it holds at both endpoints, the remaining three choices of $b$ at the two endpoints supply six half-planes defining an open forbidden region. Ties survive because all inequalities are strict. Competitors at distance at least $\sqrt{2}$ from $m$ may be skipped, since any two interior points of a unit square lie at distance strictly less than $\sqrt{2}$.

\subsection{Passing information between squares}

Each pass begins by reapplying \eqref{eq:pack-own} with the current polygons $K_i$. For every $j\neq i$, we then remove the interior of the Minkowski sum $K_j+E_k$ from $C_{ik}$. Indeed, writing $p=z+e$ with $z\in K_j$ and $e\in E_k$ gives $z=p-e\in p+E_k$ by central symmetry of $E_k$, placing $z$ inside the interiors of both squares. The outward edge normals of $K_j$ and $E_k$ suffice to describe $K_j+E_k$, since every supporting edge of a Minkowski sum arises from an edge in at least one summand. Checking bounding boxes for disjointness avoids unnecessary polygon tests.

After cutting the centre polygons, a point $z$ can be adjoined to $K_i$ whenever
\[
n\cdot z \leq h_{E_k}(n)+m_{C_{ik}}(n)
\quad\text{for every live $k$ and every outward edge normal $n$ of $E_k$.}
\]
For every live $k$ and every $p\in C_{ik}$, this implies $n\cdot(z-p)\leq h_{E_k}(n)$ for all outward edge normals $n$ of $E_k$, putting $z$ in $p+E_k$. Convexity permits replacing $K_i$ by the convex hull of the old $K_i$ and the newly certified points. In the implementation, floating-point computation suggests candidate points near the vertices of this intersection and shifted toward its centroid. Each retained lattice point is then verified against every inequality in integer arithmetic. Finding no new point yields no contradiction.

\begin{lemma}\label{lem:pack-pair}
Fix a candidate centre $p$ in interval $k$ for square $i$ and a neighbour $j$. For each live interval $l$ of $j$, consider the outward edge normals of both $E_k$ and $E_l$. If every such $l$ and normal $n$ satisfies
\begin{equation}\label{eq:pack-ban}
n\cdot p < m_{C_{jl}}(n)+h_{E_k}(n)+h_{E_l}(n),
\end{equation}
then $p$ is impossible.
\end{lemma}
\begin{proof}
In any packing of the branch, square $j$ has some centre $q\in C_{jl}$ in a live interval $l$. For every outward edge normal $n$ of $E_k$ or $E_l$, inequality \eqref{eq:pack-ban} gives
\[
n\cdot(p-q)\leq n\cdot p - m_{C_{jl}}(n) < h_{E_k}(n)+h_{E_l}(n) = h_{E_k+E_l}(n).
\]
Since the outward edge normals of $E_k+E_l$ come from its two summands, $p-q$ lies inside $E_k+E_l$. Writing $p-q=e_k+e_l$ with $e_k\in E_k$ and $e_l\in E_l$, central symmetry of $E_k$ puts $-e_k\in E_k$, so $p-e_k=q+e_l$ belongs to both $p+E_k$ and $q+E_l$. The translated cores therefore meet, and hence the interiors of squares $i$ and $j$ meet.
\end{proof}

The quantifier structure of \eqref{eq:pack-ban} saves computation. We tabulate core support values once in the distinct primitive normal directions. For each neighbour $j$ and each direction $n$, we tabulate the minimum of $m_{C_{jl}}(n)+h_{E_l}(n)$ over all live intervals $l$ of $j$, and separately the minimum over only those live intervals $l$ listing $n$ as an edge normal of $E_l$. For interval $k$, we take the first minimum if $n$ belongs to $E_k$ and the second minimum otherwise, omitting any direction whose minimum is taken over an empty set. Adding $h_{E_k}(n)$ yields a single threshold per direction valid for all remaining choices of the neighbour. The resulting forbidden polygon depends only on $j$ and $k$, so it serves every $i\neq j$ in interval $k$.

\subsection{Following the actual side normals}

A second pair test uses the moving side normals of the squares directly. It runs on pass zero and every fourth pass thereafter, avoiding loss of the square corners when the inscribed cores are small. If the interiors of two unit squares $p+Q(t)$ and $q+Q(t')$ are disjoint, then some signed side normal $a$ of one of them satisfies
\[
a\cdot(p-q)\geq h_{Q(t)}(a)+h_{Q(t')}(a).
\]
Indeed, $p-q$ lies outside the interior of the Minkowski sum $Q(t)+Q(t')$, and the outward edge normals of that sum come from its two summands.

For a normal supplied by interval $k$, let $a_0$ be its midpoint-frame direction. At each endpoint normal $a$ of $I_k$, require
\[
a\cdot p < m_{C_{jl}}(a)+\tfrac{1}{2}a\cdot a_0
+\min_{t'\in\partial I_l}h_{Q(t')}(a),
\]
where $\partial I_l$ denotes the two endpoints of $I_l$. The analogous test for a normal supplied by interval $l$ uses the midpoint-frame direction of $l$ and the endpoint supports of $I_k$, while keeping $m_{C_{jl}}(a)$.

\begin{lemma}
For distinct grid intervals, these strict endpoint tests exclude separation throughout both intervals. For coincident intervals, it suffices to require $a\cdot p<m_{C_{jl}}(a)+a\cdot a_0$ at both endpoints for each signed normal.
\end{lemma}
\begin{proof}
Fix both centres $p,q$ and the orientation of the non-supplying square. When the intervals are distinct, the signs in
\[
2h_{Q(t')}(a)=|a\cdot u(t')|+|a\cdot Ju(t')|
\]
remain fixed throughout the product of the intervals, allowing zeros only on the boundary. For a fixed normal $a$, the minimum of $h_{Q(t')}(a)$ over the other interval is therefore attained at an endpoint by concavity of the positive sinusoid. For a fixed orientation $t'$, the same fixed signs make $h_{Q(t')}(a)$ homogeneous linear in $a$. Every unit normal $a$ in the supplying interval is a nonnegative linear combination of its two endpoint normals, so the endpoint inequalities imply
\[
a\cdot(p-q)<\tfrac{1}{2}a\cdot a_0+h_{Q(t')}(a)
\]
across the supplying interval. Because $a$ and $a_0$ are unit vectors, the first term on the right is at most $1/2=h_{Q(t)}(a)$. Interchanging the supplying square treats the remaining four directions.

In a common interval, the signs in $2h_{Q(t')}(a)$ may change. Both squares contain the disc of radius $1/2$, so their combined support satisfies $h_{Q(t)}(a)+h_{Q(t')}(a)\geq 1\geq a\cdot a_0$ for every unit vector $a$. Since $a\cdot a_0$ is homogeneous linear in $a$, the endpoint inequalities interpolate across the interval by nonnegative linear combination as before.
\end{proof}

In this test as well, the implementation takes minima by direction across live intervals $l$, incorporating the common-interval bound separately. Additional inequalities can only shrink the forbidden region and therefore preserve validity. In both versions of the pair test, after sorting the normal directions cyclically, we may drop the middle constraint of three consecutive constraints whenever its normal is a nonnegative linear combination of the other two and its threshold is at least the same combination of their thresholds. Cross multiplication tests this implication without computing any vertex.

\subsection{Clipping, refinement and termination}

Coordinates are stored in units of $1/D$ with $D=10^6$. For a closed outer cut we use an upper bound on the right-hand side of the $\leq$ inequality, and for an open forbidden intersection we round the right-hand sides of its strict $<$ tests down. Any rational intersection along an edge is enclosed by the four floor and ceiling corners of its coordinate box before taking a convex hull. For example, in lattice units the inequality $2x+3y\leq 5$ cuts the edge from $(0,0)$ to $(4,0)$ at $(5/2,0)$. Keeping $(2,0)$ alone would lose feasible centres. Keeping $(3,0)$ as well adds at most one grid step on this edge.

To remove an open convex forbidden region from a convex polygon, we keep every polygon vertex outside the region or on its boundary. On each edge with one endpoint inside the region and the other outside or on its boundary, we also keep the rounded enclosure of the first exit encountered when moving from the inside endpoint. This rule suffices because the surviving set is a union of closed half-plane clips whose vertices are original polygon vertices or edge crossings. On an edge with both endpoints outside, the entire edge already lies in the retained hull. On an edge with both endpoints inside, convexity keeps the whole edge inside the forbidden region, so no crossing is needed. On a mixed edge, every surviving point lies between the first exit from the inside endpoint and the outside endpoint. One walk around the polygon boundary thus replaces a separate polygon clip for every facet.

Only intervals still live for at least one square are subdivided. Each child interval inherits its parent's centre polygon for every square and then tightens the wall cuts. If $G$ denotes the resulting full grid denominator, the angular deviation from the child midpoint is at most $1/G$, since $|(2\arctan t)'|\leq 2$. Accordingly, $1+1/G$ may replace $\rho$. The child core has half-side $(D-6)/(2(1+1/G))$ in lattice units before rounding its vertices to nearest integers. The rounding error in any unit projection is at most $1/\sqrt{2}$, which stays strictly below the three units of clearance. Midpoint normals are rounded at scale $10^5$, with one extra unit of support in physical coordinates for the scaled normal. This margin covers the normal rounding error because the centre-to-witness distance in a unit square is at most $1/\sqrt{2}$.

The arithmetic bounds that follow are specific to the replay. Stored point coordinates have magnitude at most $10^7$, guaranteed by the input checks, the wall box for new witnesses, and the preservation of integer bounding boxes under clipping. Edge normals have components at most $2\cdot 10^7$, and endpoint normals have components at most $2G^2$ with $G\leq 8192$. Consequently, point projections have magnitude below $3\cdot 10^{15}$, sums of three such bounds remain below $10^{16}$, and normal determinants remain below $4\cdot 10^{16}$. These values and the differences used during clipping fit in signed $64$-bit integers. Products for rational intersections, scaled supports, and cross-multiplied comparisons use signed $128$-bit integers when needed, remaining below $10^{34}$ in magnitude even for the sum of two products of a threshold and a determinant.

By induction, every operation preserves all packings in the branch. A square left with no live interval, or a common point of two certified interior polygons, proves impossibility. Even boundary contact of those polygons suffices. Reaching a pass limit or failing to improve the polygons leaves the case open. The remaining cases require information about the geometry near the critical side length.

\section{Closing the search at the exact endpoint}\label{sec:guards}

Every search box that contains an optimal packing survives every sound infeasibility test evaluated at the rational cap $U > H$. To close such a branch in the determination of $s(18)$, we prove the lower bound $L \ge H$ on the actual container side $L$ for every valid packing in the box. The argument charges whole units of length to two separate parts of the configuration. Rows of squares stacked against the container walls contribute three units along one coordinate axis and four along the other, and two additional squares contribute two units along a direction determined by the packing itself.

Let $J(x,y) = (-y,x)$ denote the positive quarter turn. Working in coordinates measured from the lower left corner of the actual container $[0,L]^2$, let $P$ and $Q$ be corners of two distinct squares, and let $e = (a,b)$ be a unit vector with strictly positive components. Our target is the pair of inequalities
\begin{equation}\label{eq:guard-bill}
  2 \le e \cdot (Q - P) \le a(L - m) + b(L - n), \qquad \{m, n\} = \{3, 4\}.
\end{equation}
Writing $x_+ = \max(x,0)$, positivity of $a$ and $b$ together with Cauchy's inequality bounds the right-hand side above by $\sqrt{(L - 3)_+^2 + (L - 4)_+^2}$. For $L \le 4$ this radical is at most $1$, contradicting the lower bound $2$. For $L > 4$ squaring yields $(L - 3)^2 + (L - 4)^2 \ge 4$, which reduces to $2L^2 - 14L + 21 \ge 0$. Because the smaller root of this quadratic lies below $4$, it follows that $L \ge H$.

Figure~\ref{fig:probes} illustrates the two charges in the construction.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.57,every node/.style={font=\small\sffamily}]
\draw[ink] (0,0) rectangle (4.82287566,4.82287566);
\draw[draw=ink,fill=ink!5] (1.0000000,3.0000000) -- (0.0000000,3.0000000) -- (0.0000000,2.0000000) -- (1.0000000,2.0000000) -- cycle; \node at (0.500000,2.500000) {1};
\draw[draw=ink,fill=ink!5] (1.0000000,1.0000000) -- (0.0000000,1.0000000) -- (0.0000000,0.0000000) -- (1.0000000,0.0000000) -- cycle; \node at (0.500000,0.500000) {2};
\draw[draw=ink,fill=ink!5] (1.3800000,2.0000000) -- (0.3800000,2.0000000) -- (0.3800000,1.0000000) -- (1.3800000,1.0000000) -- cycle; \node at (0.880000,1.500000) {4};
\draw[draw=ink,fill=blueprint!29] (1.7257081,3.8228757) -- (0.8142703,3.4114378) -- (1.2257081,2.5000000) -- (2.1371459,2.9114378) -- cycle; \node at (1.475708,3.000) {5};
\draw[draw=ink,fill=blueprint!29] (2.6935730,4.1093135) -- (1.7821351,3.6978757) -- (2.1935730,2.7864378) -- (3.1050108,3.1978757) -- cycle; \node at (2.443573,3.447876) {11};
\draw[draw=ink,fill=ink!5] (3.8228757,4.8228757) -- (2.8228757,4.8228757) -- (2.8228757,3.8228757) -- (3.8228757,3.8228757) -- cycle; \node at (3.322876,4.322876) {13};
\draw[draw=ink,fill=ink!5] (4.8228757,4.8228757) -- (3.8228757,4.8228757) -- (3.8228757,3.8228757) -- (4.8228757,3.8228757) -- cycle; \node at (4.322876,4.322876) {18};
\draw[blueprint,very thick,dashed] (.72,0)--(.72,3);
\draw[blueprint,very thick,dashed] (4.82287566,4.10287566)--(2.82287566,4.10287566);
\draw[rust,very thick] (1,3)--(2.82287566,3.82287566);
\fill[rust] (1,3) circle (1.6pt) node[above left] {$P$};
\fill[rust] (2.82287566,3.82287566) circle (1.6pt) node[anchor=west,xshift=2pt,yshift=-3.2pt] {$Q$};
\draw[ink,<->] (1,2.46)--(2.82287566,2.46) node[midway,below] {$H-3$};
\draw[ink,<->] (3.19,3)--(3.19,3.82287566);
\node[anchor=west] at (3.22,3.4) {$H-4$};
\draw[ink!65,dotted] (1,3)--(1,2.46) (2.82287566,3.82287566)--(2.82287566,2.46) (1,3)--(3.19,3);
\end{tikzpicture}
\caption{Seven tiles from Figure~\ref{fig:pack} suffice to see equality. The dashed probes $x=0.72$ and $y=H-0.72$ cross three tiles from below and two from the right. The solid segment from $P=(1,3)$ to $Q=(H-2,H-1)$ crosses tiles $5$ and $11$, one unit in each. The search verifies the inequalities over entire regions of poses.}\label{fig:probes}
\end{figure}

\paragraph{Coordinates and enclosures.}
We formulate every test so that its strict inequalities and its transformation under frame changes remain explicit. All numerical enclosures are maintained in the rational container $[0,U]^2$. If the actual container is $(\alpha, \beta)+[0,L]^2$ inside $[0,U]^2$, then coordinates relative to the actual container are obtained by subtracting $(\alpha, \beta)$ when interpreting a wall inequality. Under a symmetry of $[0,U]^2$, the origin to subtract transforms correspondingly. For example, in the opposite frame $(U - y, U - x)$ the lower left corner of the actual container lies at $(U - \beta - L, U - \alpha - L)$. Every test below depends solely on coordinate differences or on the nonemptiness of a common probe intersection, so the unknown translation cancels identically.

Before applying a test, one may transform $[0,U]^2$ by any symmetry generated by interchanging coordinates and reflecting either coordinate across $U/2$. Modulo quarter turns, orientation-preserving symmetries leave each axis angle invariant, and orientation-reversing symmetries send an axis angle $\theta$ to $\pi/2 - \theta$, reversing the endpoints of every angle band.

For each square we retain its centre box separately in each surviving angle band. Inside a fixed quadrant the axis components vary monotonically, so their intervals are determined by their values at the band endpoints. Every interval sum and product is evaluated over the full image of the operation on its input intervals. A single-square test must succeed in every surviving band of that square, and a two-square test must succeed in every pair of surviving bands. Taking the interval hull over bands also gives a sound enclosure. Subscripts $-$ and $+$ on coordinates indicate lower and upper enclosure endpoints.

\subsection{Charging a row to a wall}

Work in a local frame whose left and bottom container walls lie on the coordinate axes, and consider a square with centre $(X, Y)$. In each surviving angle band, select a signed side direction $(c, s)$ by a quarter turn to maximize the lower enclosure endpoint of $c$, and require this lower endpoint to exceed $7/10$. Associate with this square the corner
\[
  (p, q) = (X, Y) + \tfrac{1}{2}(c - s, c + s).
\]
Intersecting a vertical line $x = \xi$ with the two opposite faces normal to $J(c, s) = (-s, c)$ yields an interior vertical chord whenever $|\xi - X| < (c - |s|)/2$. This chord has length $1/c$ and midpoint ordinate $Y + (\xi - X)s/c$. Accordingly, in any band satisfying $c \ge c_0>7/10$ and $|s| \le d$, every $\xi$ in the open window
\[
  \bigl(X_+ - (c_0 - d)/2,\ X_- + (c_0 - d)/2\bigr)
\]
satisfies $|\xi - X| < (c_0 - d)/2 \le (c - |s|)/2$, and the midpoint ordinate of the chord lies in the interval
\[
  [Y_- - d/c_0,\ Y_+ + d/c_0].
\]
For a row of $v$ distinct squares with a designated last member, intersect these open windows over all $v$ squares and over all of their surviving bands, and require the lower midpoint bound of the last square to strictly exceed the upper midpoint bound of every other member of the row.

\begin{lemma}\label{lem:wall-probe}
For every probe $\xi$ in this common window intersection, the corner $(p, q)$ of the last square satisfies
\[
  p \ge c + \max(0, -s), \qquad q \ge v + (p - \xi)s/c.
\]
\end{lemma}

\begin{proof}
The leftmost point of the last square has abscissa $X - (c + |s|)/2$, which is nonnegative because the square lies to the right of the left wall. Hence
\[
  p = X + \frac{c - s}{2} \ge \frac{c + |s|}{2} + \frac{c - s}{2} = c + \max(0, -s).
\]
Along the vertical line $x = \xi$, the $v$ open chords lie inside the pairwise disjoint interiors of the $v$ squares and start at or above the bottom wall. Each chord has length $1/c' \ge 1$ for its square's horizontal component $c'$, and the midpoint test places the last chord strictly above the remaining $v - 1$ chords. Consequently the upper endpoint of the last chord has ordinate at least $v$. Using $c^2 + s^2 = 1$, that upper ordinate is
\[
  Y + (\xi - X)\frac{s}{c} + \frac{1}{2c}
  = Y + \frac{c + s}{2} - \left(X + \frac{c - s}{2} - \xi\right)\frac{s}{c}
  = q - (p - \xi)\frac{s}{c},
\]
which gives the second inequality.
\end{proof}

\paragraph{One row.}
Let $0 < r \le b/a \le R$ enclose the slopes of all candidate unit directions $e = (a, b)$. Choose constants $c_0$ and $d$ satisfying $c \ge c_0>7/10$ and $|s| \le d$ across every surviving band of the last square, and set $\epsilon = d/(1 + c_0)$. The one-row test checks that the common open window intersects the open interval
\[
  \bigl(p_+ - (1 - \epsilon)c_0/R,\ p_- - \epsilon/r\bigr).
\]
Choosing $\xi$ in this intersection gives $\epsilon/r < p - \xi < (1 - \epsilon)c_0/R$, so the quantity $z = (b/a)(p - \xi)/c$ satisfies $\epsilon \le z \le 1 - \epsilon$. Lemma~\ref{lem:wall-probe} then implies
\[
  ap + bq - a - bv \ge a\bigl(c - 1 + \max(0, -s) + zs\bigr) \ge 0.
\]
Indeed, the sum $\max(0, -s) + zs$ equals $zs \ge \epsilon s$ when $s \ge 0$ and $(1 - z)(-s) \ge \epsilon(-s)$ when $s < 0$, so for either sign of $s$ we have
\[
  \max(0, -s) + zs \ge \epsilon |s| = \frac{d|s|}{1 + c_0} \ge \frac{s^2}{1 + c} = 1 - c.
\]
Applying this test with $v = 3$ at $P$ yields $aP_x + bP_y \ge a + 3b$. Applying it with $v = 2$ at $Q$ in the opposite frame $(U - y, U - x)$, where the reverse direction $-e$ becomes $(b, a)$ and the slope interval becomes $[1/R, 1/r]$, yields $b(L - Q_y) + a(L - Q_x) \ge b + 2a$. Subtracting these two charges $a + 3b$ and $b + 2a$ from $(a + b)L$ establishes the upper bound in~\eqref{eq:guard-bill}.

\paragraph{Two perpendicular rows.}
A second variant registers both a vertical row of $v$ squares and a horizontal row of $h$ squares terminating at the same square. The horizontal row is tested after interchanging the coordinates. Requiring $c > 3/4$ for the last square in both frames ensures that the chosen horizontal axis is unique in each frame, taking the form $(c, s)$ in the original frame and $(c, -s)$ in the swapped frame, and that the resulting corners coincide as $(p, q)$ and $(q, p)$. Let $(v_-, v_+)$ and $(h_-, h_+)$ be the common open probe windows of the vertical and horizontal rows after their midpoint tests pass. The test requires
\[
  \max\{0,\ p_+ - v_+,\ (q_+ - h_+)/r\} < \min\{p_- - v_-,\ (q_- - h_-)/R\}.
\]
Fix any scalar $t$ strictly between these bounds, and for each realization set $\xi = p - t$ and $\eta = q - (b/a)t$. Because $t > 0$ and $r \le b/a \le R$, these realization-dependent probes satisfy $\xi \in (v_-, v_+)$ and $\eta \in (h_-, h_+)$. Applying Lemma~\ref{lem:wall-probe} to each row gives
\[
  q \ge v + t\frac{s}{c}, \qquad p \ge h - \frac{b}{a}t\frac{s}{c}.
\]
Multiplying the second inequality by $a$, the first by $b$, and adding cancels the terms involving $ts/c$ and gives $ap + bq \ge ah + bv$. A square may appear in both the vertical row and the horizontal row at the same end, since each inequality depends solely on its own row. Repeating this test at $Q$ in the half-turn frame $(U - x, U - y)$ expresses $-e$ as $(a,b)$ with the same slope interval $[r,R]$, giving $a(L - Q_x) + b(L - Q_y) \ge ah' + bv'$. Requiring the combined row counts $h + h'$ and $v + v'$ to equal $3$ and $4$ in either order yields the upper bound in~\eqref{eq:guard-bill}. In both wall variants, the two ends use disjoint sets of squares.

\subsection{Charging the two intervening squares}

Select two distinct squares that belong to neither wall configuration. Because every point of a closed square is a limit of its interior points and distinct squares have disjoint interiors, no point of a wall square can belong to the interior of either intervening square. This holds for $P$ and $Q$ even when either corner is a point of boundary contact.

\paragraph{Straight traversal.}
Put $D = Q - P$. Verify from the corner enclosures that both components of $D$ are strictly positive, bound the slope $D_y / D_x$ by its extreme values on the corner boxes of $P$ and $Q$, and supply this slope interval to the wall tests. For each intervening square, with centre $z$, choose a signed side direction $u$ in each surviving band satisfying
\begin{align*}
  D \cdot u - |D \cdot Ju| &> 2|\det(D, z - P)|, \\
  (P - z) \cdot u &< 1/2, \qquad (Q - z) \cdot u > -1/2.
\end{align*}
The first inequality implies $D \cdot u > |D \cdot Ju| \ge 0$. Expressing a point on the line through $P$ and $Q$ as $z + xu + yJu$, the collinearity relation $\det(D, z - P + xu + yJu) = 0$ becomes
\[
  y(D \cdot u) = x(D \cdot Ju) - \det(D, z - P)
\]
via $\det(D, u) = -D \cdot Ju$ and $\det(D, Ju) = D \cdot u$. Evaluating at $x = \pm 1/2$ yields $|y| < 1/2$, so the open chord between the two opposite faces $x = -1/2$ and $x = 1/2$ lies inside the interior of the square. Since $P$ and $Q$ lie on the line and outside the interior of the square, the inequalities $(P - z) \cdot u < 1/2$ and $(Q - z) \cdot u > -1/2$ force $(P - z) \cdot u \le -1/2$ and $(Q - z) \cdot u \ge 1/2$. Together with $D \cdot u > 0$, this places the full open chord inside the segment $PQ$. Each chord has length at least $1$, and the two open chords are disjoint, proving the lower bound in~\eqref{eq:guard-bill} with $e = D / \|D\|$.

To verify these inequalities over boxes, expand $\det(D, z - P) = \det(Q, z) - \det(Q, P) - \det(P, z)$. This expression is affine in each of $P$, $Q$, and $z$ separately, so the maximum of $|\det(D, z - P)|$ over the product of the three boxes occurs at box vertices. We compare twice this maximum against the minimum of $D \cdot (u \pm Ju)$ over all box-vertex differences $D = Q - P$ and both endpoint unit vectors of the angle band for $u$. Any positive lower bound confirmed at the two band endpoints extends across the entire arc, because each intermediate unit vector is a nonnegative combination of the endpoint vectors whose coefficients sum to at least $1$ by the triangle inequality. For the remaining two dot products, direct evaluation on component boxes suffices.

\paragraph{Separation by a side normal.}
When centre boxes are wide, the line through $P$ and $Q$ can fail to cross opposite faces throughout the enclosure. A second test lets a separating side normal of the two intervening squares supply the direction $e$. Denote their centres by $f$ and $g$, let $u$ and $v$ be their respective unit side directions strictly in the first quadrant, and set $\Delta = g - f$. Supply to the wall tests a slope interval covering both $u$ and $v$ across all surviving bands. Define
\[
  A = u \cdot (f - P), \quad T_P = Ju \cdot (f - P), \qquad
  B = v \cdot (Q - g), \quad T_Q = Jv \cdot (Q - g).
\]
For each pair $(w, T) \in \{(A, T_P), (B, T_Q)\}$, require either $w \ge 1/2$, or both $w > -1/2$ and $|T| < 1/2$. The second alternative also forces $w \ge 1/2$ by noninteriority of $P$ and $Q$. Next require
\[
  |Ju \cdot \Delta| < 1, \quad |Jv \cdot \Delta| < 1, \qquad
  u \cdot \Delta > -1, \quad v \cdot \Delta > -1.
\]
The Minkowski difference of the two centred unit squares is a convex polygon whose edge normals belong to $\{\pm u, \pm Ju, \pm v, \pm Jv\}$, because a supporting edge of the difference requires a parallel edge in at least one summand. Writing $C = u \cdot v$ and $S = u \cdot Jv$, we have $C > 0$ and $C^2 + S^2 = 1$, and the support distance along each of these eight normals equals $(1 + C + |S|)/2 \ge 1$. Disjointness of interiors places $\Delta$ outside the interior of the centred difference, so $\Delta$ achieves at least this support distance along one of the eight normals. The four strict inequalities above eliminate $\pm Ju$, $\pm Jv$, $-u$, and $-v$, leaving either $u \cdot \Delta \ge (1 + C + |S|)/2$ or $v \cdot \Delta \ge (1 + C + |S|)/2$.

For $S \ne 0$, require in addition the two inequalities
\[
  \tfrac{1}{2} + \operatorname{sgn}(S)\, T_Q \ge \frac{|S|}{1 + C}, \qquad
  \tfrac{1}{2} - \operatorname{sgn}(S)\, T_P \ge \frac{|S|}{1 + C}.
\]
Setting $t_u = u_y / (1 + u_x)$ and $t_v = v_y / (1 + v_x)$, the signed ratio takes the form
\[
  \frac{S}{1 + C} = \frac{t_u - t_v}{1 + t_u t_v},
\]
which increases with $t_u$ and decreases with $t_v$. For each attainable strict sign of $S$ on a pair of angle bands, the corresponding pair of bounds is tested using the extreme ratio and the least favourable transverse bounds on $T_P$ and $T_Q$. A band pair straddling $S = 0$ requires testing both signs.

Projecting $Q - P = (f - P) + \Delta + (Q - g)$ along $u$ when $u$ separates the squares, and using $Q - g = Bv + T_Q Jv$ together with $A, B \ge 1/2$, gives
\[
  u \cdot (Q - P) \ge \tfrac{1}{2} + \tfrac{1 + C + |S|}{2} + \tfrac{C}{2} + S T_Q.
\]
When $S = 0$ we have $C = 1$ and the right-hand side equals $2$. When $S \ne 0$, multiplying the bound on $T_Q$ by $|S|$ gives $|S|/2 + S T_Q \ge S^2/(1 + C) = 1 - C$, so $u \cdot (Q - P) \ge 2$. When $v$ separates the squares, expanding $f - P = Au + T_P Ju$ replaces the final term by $-S T_P$, and the bound on $T_P$ yields $v \cdot (Q - P) \ge 2$ in the same way. Because both $u$ and $v$ lie within the slope interval passed to the wall tests, choosing $e$ to be the separating axis proves~\eqref{eq:guard-bill} without first deciding which two faces separate the squares.

\section{Completing the cover}
\label{sec:final}
\subsection{Orbit partition and binary decision-tree covers}

Write $R=S$ for the rack of Section~\ref{sec:rack}. In each orbit take the lexicographically first missing triple. Number its representative from zero in increasing order of the occupied mask $\sum_{i\in O}2^i$, where $O$ is the set of selected indices.
After a symmetry the packing lies in the initial continuous pose space $\mathcal{X}_O$, where each tile $i \in O$ retains continuous centre coordinates $(x_i, y_i) \in [0, U]^2$ and half-angle parameter $t_i = \tan(\theta_i/2) \in [0, 1]$ subject solely to the $[0, U]^2$ wall insets and nearest-rack ownership inequalities.

Subdomains of $\mathcal{X}_O$ are carved out by finite sequences of closed cuts. At half-angle band resolution $B \in \{32, 64, 128\}$, an admissible cut on a tile $i \in O$ takes one of three paired forms. A horizontal cut imposes $x_i \le v \cdot 10^{-6}$ or $x_i \ge v \cdot 10^{-6}$ for an integer $v \in \{0, \dots, 4822876\}$. A vertical cut imposes $y_i \le v \cdot 10^{-6}$ or $y_i \ge v \cdot 10^{-6}$ for an integer $v \in \{0, \dots, 4822876\}$. An angle cut imposes $t_i \le k/B$ or $t_i \ge k/B$ for an integer $1 \le k \le B - 1$. A finite collection $\mathcal{T}$ of cut sequences is accepted as a complete binary decision tree when either $\mathcal{T}$ consists solely of the empty sequence, or every sequence in $\mathcal{T}$ begins with the same tile index $i$, cut type, and threshold, and deleting the two complementary first cuts leaves two nonempty subcollections that recursively satisfy the same condition. For any cut sequence $P$, let $\mathcal{D}(P) \subseteq \mathcal{X}_O$ denote the closed subset of poses satisfying all inequalities in $P$.

The program implements angle cuts by removing whole bands. For each tile take $d$ to be the largest lower cut index (default $0$) and $e$ the smallest upper cut index (default $B$) along the entire path. If $d<e$, bands $d,\ldots,e-1$ cover the closed interval $[d/B,e/B]$, including both endpoints. If $d>e$ the region is empty. A singleton $d=e$ would require special handling. Taking these maxima and minima over the cut lists of all $428$ terminals gives no such singleton. Exactly one path has incompatible bounds, $64\le128t_{10}\le43$ in orbit $82$.

\begin{lemma}
\label{lem:tree-cover}
Let $\mathcal{D} \subseteq \mathcal{X}_O$ be any pose domain, and let $\mathcal{T}$ be a finite collection of cut sequences accepted as a complete binary decision tree. Then
\[
\mathcal{D} = \bigcup_{P \in \mathcal{T}} \bigl(\mathcal{D} \cap \mathcal{D}(P)\bigr).
\]
\end{lemma}

\begin{proof}
We proceed by induction on the maximum length of a sequence in $\mathcal{T}$. If $\mathcal{T} = \{\emptyset\}$, then $\mathcal{D}(\emptyset) = \mathcal{X}_O$ and the identity holds immediately. Otherwise, every sequence in $\mathcal{T}$ begins with one of the two complementary closed inequalities $\phi \le c$ or $\phi \ge c$ for a single coordinate or half-angle variable $\phi$ of a fixed tile $i \in O$ and a single rational threshold $c$. Let $\mathcal{T}_-$ and $\mathcal{T}_+$ be the two nonempty subcollections obtained by removing this first cut from the sequences starting with $\phi \le c$ and $\phi \ge c$, respectively. Every pose in $\mathcal{D}$ satisfies at least one of $\phi \le c$ or $\phi \ge c$, with boundary poses satisfying both. Applying the induction hypothesis to $\mathcal{T}_-$ on $\mathcal{D} \cap \{\phi \le c\}$ and to $\mathcal{T}_+$ on $\mathcal{D} \cap \{\phi \ge c\}$ yields
\[
\mathcal{D} = \bigl(\mathcal{D} \cap \{\phi \le c\}\bigr) \cup \bigl(\mathcal{D} \cap \{\phi \ge c\}\bigr) = \bigcup_{P \in \mathcal{T}} \bigl(\mathcal{D} \cap \mathcal{D}(P)\bigr). \qedhere
\]
\end{proof}

\subsection{From exploratory cuts to a certificate}
Exploratory searches at smaller square sides produce compact cut trees for the $187$ symmetry orbits of $18$ occupied marks. An exclusion proved at a smaller side cannot transfer to the larger cap $U$, because enlarging the container expands the feasible set. Any complete collection of coordinate and angle cuts still covers the full parameter space at every side $L \le U$. We therefore transport the cut lists from an exploratory search and discard every earlier verdict.

In the public certificate~\cite{Mira}, the cut lists are retained for $181$ of the $187$ mask classes, with ten of them reset to an unsplit root on $128$ angle bins. For each of these $181$ classes, the verifier confirms that the cuts cover the full domain and rechecks every terminal leaf from scratch at the cap $U$, restoring all orientations, wall constraints, and mark inequalities. All these terminals certify impossibility, leaving the six endpoint classes $53$, $55$, $82$, $92$, $115$, and $137$ for separate analysis.

\subsection{Exceptional root constructions and symmetry reductions}

At cap $U = 4.822876$, the pose kernel of Section~\ref{sec:kernel} certifies $181$ of the $187$ canonical orbits to be completely empty, using bare initialization and complete binary decision trees alone. Because the outer enclosures preserve every feasible pose, no packing of side $L \le U$ can occur in any of those $181$ orbits. The remaining $6$ orbits (canonical orbit indices $53$, $55$, $82$, $92$, $115$, and $137$) retain unresolved enclosures at side $U$.

The proof makes no prior assumption about which orbits or configurations can be feasible at equality $L = H$, and no claim is made that all six surviving orbits contain packings of side $H$. The elimination of $181$ orbits at $U > H$ proves that every packing of side $L \le U$ lies in one of the six remaining orbits, and the certificate on those six orbits proves the implication $L \ge H$ for all packings represented by poses in $[0, U]^2$. The verifier additionally checks that orbit $53$ contains exact placements achieving side $H$, and the appendix gives an exact placement in orbit $137$. We make no attainment assertion for the remaining four orbits.

Before final binary-tree refinement and endpoint-guard checks, the six surviving orbits construct their root domains by four distinct schemes.

\begin{enumerate}
\item \textbf{Contiguous coordinate slabs in orbit $55$.} The horizontal centre coordinate $x_9$ of rack site $9$ is covered by a contiguous chain of closed slabs $[a_{k-1}, a_k]$ with $0 = a_0 < a_1 < \dots < a_m = U$, where the $k$-th root imposes $x_9 \ge a_{k-1}$ and $x_9 \le a_k$ (omitting the vacuous endpoint bounds $x_9 \ge 0$ and $x_9 \le U$).

\item \textbf{Stabilizer-minimum coordinate slabs in orbit $53$.} The stabilizer $G_O = \{g \in D_4 \mid g(O) = O\}$ has order $4$, and every element of $G_O$ acts with square equal to the identity on $O$. Under the four symmetries in $G_O$, the vertical coordinate $y_5$ of rack site $5$ moves across the four coordinates $y_5$, $x_{15}$, $U - x_5$, and $U - y_{15}$ of the paired sites $5$ and $15$. For each slab $[a_{k-1}, a_k]$ of a contiguous partition $0 = a_0 < a_1 < \dots < a_m = U$, the verifier constructs a root imposing $y_5 \le a_k$ together with the four simultaneous lower bounds
\[
y_5 \ge a_{k-1}, \qquad x_{15} \ge a_{k-1}, \qquad x_5 \le U - a_{k-1}, \qquad y_{15} \le U - a_{k-1},
\]
omitting the lower bounds when $a_{k-1} = 0$ and the upper bound when $a_k = U$.

\item \textbf{Stabilizer-reflection pairing in orbits $82$ and $92$.} Each of these two orbits begins with a verified complete binary decision tree $\{P_0, \dots, P_{r-1}\}$ covering $\mathcal{X}_O$ at angle resolution $B = 128$, together with an orbit-stabilizing reflection $g \in D_4$. Orbit $82$ uses the diagonal reflection $(x, y) \mapsto (y, x)$ and the three-leaf subset $A=\{0,4,5\} \subset \{0, \dots, r-1\}$. Orbit $92$ uses the horizontal-axis reflection $(x, y) \mapsto (x, U - y)$ and the two-leaf subset $A=\{1,2\} \subset \{0, \dots, r-1\}$. Let $h$ be the involutive permutation of $O$ induced by $g$, and let $\tau_g \colon \mathcal{X}_O \to \mathcal{X}_O$ be the corresponding involutive action on poses. Every base leaf $P_j$ with $j \notin A$ is kept unchanged as a root. For $a,b\in A$ with $a\le b$, including $a=b$, the verifier forms a paired root $P_a \cup \widetilde{P}_b$, producing $6$ paired roots for orbit $82$ and $3$ paired roots for orbit $92$. Here $\widetilde{P}_b$ is constructed cut by cut from $P_b$. Every coordinate cut on site $i \in O$ maps in exact $10^{-6}$-grid arithmetic to the image coordinate of site $h(i)$, swapping horizontal and vertical axes when $g$ exchanges coordinates and replacing a threshold $v$ by $4822876 - v$ with reversed inequality sense when $g$ negates that coordinate. Every angle cut on site $i \in O$ with threshold $v/B$ ($1 \le v \le B - 1$) maps to site $h(i)$ via the rational value $z = B(B - v)/(B + v)$. An upper cut $t_i \le v/B$ becomes the outward-rounded lower cut $t_{h(i)} \ge (\lceil z \rceil - 1)/B$ when $\lceil z \rceil - 1 \ge 1$ and is omitted otherwise. A lower cut $t_i \ge v/B$ becomes the outward-rounded upper cut $t_{h(i)} \le (\lfloor z \rfloor + 1)/B$ when $\lfloor z \rfloor + 1 \le B - 1$ and is omitted otherwise.

\item \textbf{Unreflected base roots in orbits $115$ and $137$.} Every leaf of the verified $B = 128$ base binary decision tree is retained directly as a root. Orbit $115$ subdivides these roots by secondary binary decision trees, and orbit $137$ closes all $6$ of its base leaves directly as terminal regions.
\end{enumerate}

\begin{lemma}
\label{lem:root-cover}
Let $O$ be one of the six surviving orbits, with stabilizer $G_O = \{g \in D_4 \mid g(O) = O\}$. For every pose $x \in \mathcal{X}_O$ arising from a packing of true container side $L \le U$, there exists $g \in G_O$ such that $g \cdot x$ lies in at least one constructed root of orbit $O$.
\end{lemma}

\begin{proof}
For orbits $115$ and $137$, the constructed roots are the leaves of a complete binary decision tree covering $\mathcal{X}_O$, so the claim follows from Lemma~\ref{lem:tree-cover} with $g$ equal to the identity. For orbit $55$, every pose in $\mathcal{X}_O$ satisfies $0 \le x_9 \le U$, so $x_9$ lies in at least one closed slab $[a_{k-1}, a_k]$ of the contiguous partition of $[0, U]$, again with $g$ equal to the identity.

For orbit $53$, the four elements of $G_O$ map the scalar coordinate $y_5$ transitively across the four quantities $y_5$, $x_{15}$, $U - x_5$, and $U - y_{15}$. Choosing $g \in G_O$ so that $y_5(g \cdot x)$ achieves the minimum of those four values produces a pose $x' = g \cdot x \in \mathcal{X}_O$ satisfying
\[
y_5(x') \le \min\bigl\{x_{15}(x'),\, U - x_5(x'),\, U - y_{15}(x')\bigr\}.
\]
Since $y_5(x') \in [0, U]$, some closed slab $[a_{k-1}, a_k]$ contains $y_5(x')$. Then $y_5(x') \le a_k$, and each of the four coordinates $y_5(x')$, $x_{15}(x')$, $U - x_5(x')$, and $U - y_{15}(x')$ is at least $y_5(x') \ge a_{k-1}$. Hence $x'$ satisfies all root cuts for that slab.

For orbits $82$ and $92$, Lemma~\ref{lem:tree-cover} guarantees that both $x$ and $\tau_g(x)$ lie in $\bigcup_{j=0}^{r-1} \mathcal{D}(P_j)$. If either $x$ or $\tau_g(x)$ belongs to $\mathcal{D}(P_j)$ for some $j \notin A$, then that pose lies in the retained base root $P_j$. Otherwise, there exist indices $a, b \in A$ with $x \in \mathcal{D}(P_a)$ and $\tau_g(x) \in \mathcal{D}(P_b)$. Because $\tau_g$ is an involution, replacing $x$ by $\tau_g(x)$ exchanges the ordered pair $(a, b)$ with $(b, a)$. Choosing the representative with $a \le b$ gives $x' \in \mathcal{D}(P_a) \cap \tau_g(\mathcal{D}(P_b))$.

We verify that $\tau_g(\mathcal{D}(P_b)) \subseteq \mathcal{D}(\widetilde{P}_b)$. Every coordinate cut in $P_b$ transforms identically under the affine reflection $g$, so every reflected coordinate cut in $\widetilde{P}_b$ holds throughout $\tau_g(\mathcal{D}(P_b))$. For an angle cut on a tile $i \in O$, represent the tile's orthogonal axes by $u = (\cos\theta, \sin\theta)$ and $Ju = (-\sin\theta, \cos\theta)$ with $\theta \in [0, \pi/2]$. Under any reflection $g \in D_4$, the four signed edge directions $\{\pm u, \pm Ju\}$ map to the orthogonal frame whose chosen first-quadrant axis has angle $\theta' = \pi/2 - \theta \in [0, \pi/2]$. Its half-angle parameter satisfies
\[
t' = \tan\!\left(\frac{\theta'}{2}\right) = \tan\!\left(\frac{\pi}{4} - \frac{\theta}{2}\right) = \frac{1 - \tan(\theta/2)}{1 + \tan(\theta/2)} = \frac{1 - t}{1 + t}.
\]
The map $t \mapsto (1 - t)/(1 + t)$ is a strictly decreasing involution on $[0, 1]$ sending $v/B$ to $(B - v)/(B + v) = z/B$, where $z = B(B - v)/(B + v) \in (0, B)$. Thus $t_i \le v/B$ implies $t_{h(i)}' \ge z/B$, and $t_i \ge v/B$ implies $t_{h(i)}' \le z/B$. For every real number $z$, the strict inequalities
\[
\lceil z \rceil - 1 < z < \lfloor z \rfloor + 1
\]
hold identically, so $(\lceil z \rceil - 1)/B < z/B < (\lfloor z \rfloor + 1)/B$. Every reflected angle cut kept in $\widetilde{P}_b$ is therefore satisfied on $\tau_g(\mathcal{D}(P_b))$, and any cut omitted because $\lceil z \rceil - 1 \le 0$ or $\lfloor z \rfloor + 1 \ge B$ drops a bound that is vacuous on $[0, 1]$. Consequently $x' \in \mathcal{D}(P_a) \cap \mathcal{D}(\widetilde{P}_b) = \mathcal{D}(P_a \cup \widetilde{P}_b)$, proving the lemma.
\end{proof}

\subsection{Enumeration size and practical reductions}

Across all $187$ canonical orbits, the verified certificate contains $428$ terminal regions in total. The $181$ empty orbits account for $235$ terminal regions, an average of roughly $1.3$ leaves per eliminated orbit. The $6$ surviving orbits contribute the remaining $193$ terminal regions, divided as $114$ in orbit $53$, $15$ in orbit $55$, $6$ in orbit $137$, $19$ in orbit $92$, $20$ in orbit $82$, and $19$ in orbit $115$. The ledger below lists the six surviving orbits by their missing triples together with their terminal region counts.

\begin{table}[htbp]\centering
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
Orbit & Missing & Empty & Chord & Facing & Paired & Total\\\midrule
53 & 4, 10, 16 & 43 & 42 & 29 & 0 & 114\\
55 & 0, 10, 16 & 8 & 4 & 3 & 0 & 15\\
82 & 4, 11, 14 & 14 & 0 & 0 & 6 & 20\\
92 & 4, 5, 14 & 10 & 0 & 0 & 9 & 19\\
115 & 4, 10, 11 & 14 & 0 & 0 & 5 & 19\\
137 & 4, 5, 10 & 0 & 0 & 0 & 6 & 6\\
\midrule
& Total & 89 & 46 & 32 & 26 & 193\\\bottomrule
\end{tabular}
\caption{Terminal regions in the six exceptional orbits. Facing uses one row per end. Paired uses perpendicular wall probes with the facing test. Regions may share boundary poses.}\label{tab:ledger}
\end{table}

For the first $235$ regions the checker runs $94$ jobs at $B=32$, eight at $64$ and $133$ at $128$. Only $33$ of these jobs reach the fine stage. The six remaining classes illustrate two further savings.
\begin{itemize}
\item \textbf{Two-level symmetry factoring.} Global $D_4$-invariance of the rack reduces $1330$ occupied subsets to $187$ orbits. Inside symmetric surviving orbits, the orbit stabilizer $G_O$ provides a second reduction. In orbit $53$, restricting to the $G_O$-minimum turns every slab lower bound into four simultaneous coordinate constraints on tiles $5$ and $15$. In orbits $82$ and $92$, reflection pairing replaces deep independent trees on the stubborn leaves in $A$ with $6$ and $3$ tighter paired intersections, respectively.
\item \textbf{Shared-tile perpendicular probes.} Because the perpendicular-probe guard of Section~\ref{sec:guards} combines projection support inequalities across horizontal and vertical rows without requiring the two row tile sets to be disjoint, corner tiles may contribute to both rows. Applying this guard with the two-face middle test closes all $6$ base leaves of orbit $137$ directly without further subdivision.
\end{itemize}
\begin{proof}[Proof of Theorem~\ref{thm:s18}]
Lemma~\ref{lem:upper} gives $s(18)\le H$.

For the lower bound, let $\mathcal{P}$ be any packing of eighteen unit squares with pairwise disjoint interiors in an axis-aligned square container $Q_L$ of side $L$. If $L > U = 4.822876$, then $L > H$ since $(2U - 7)^2 > 7$. Assume therefore that $L \le U$, and translate $Q_L$ inside $[0, U]^2$. Selecting a rack point closest to each tile centre in that tile's rotated $\ell_\infty$ norm assigns eighteen distinct points of $R$ to the tiles. Applying an element of $D_4$ yields a congruent packing of the same side $L$ whose occupied rack subset is one of the $187$ canonical orbit representatives $O$, giving a pose $x \in \mathcal{X}_O$.

If $O$ is one of the $181$ eliminated orbits, Lemma~\ref{lem:tree-cover} places $x$ in one of the $235$ terminal regions of its verified binary decision tree. Each such terminal region is initialized from bare rack domains and proved empty at cap $U$ by the outward-rounded pose kernel of Section~\ref{sec:kernel}, contradicting the existence of $\mathcal{P}$.

Hence $O$ belongs to the six surviving orbits. By Lemma~\ref{lem:root-cover}, some symmetry $g \in G_O$ maps $x$ to a pose $x' = g \cdot x \in \mathcal{X}_O$ of the same true container side $L$ lying in a constructed root of orbit $O$. By Lemma~\ref{lem:tree-cover}, the binary decision tree attached to that root places $x'$ in one of the $193$ terminal regions of the six surviving orbits. Every terminal region is reinitialized from bare rack domains and processed by the pose kernel of Section~\ref{sec:kernel}. Because $x'$ exists, it cannot belong to a terminal region certified empty at cap $U$. Therefore $x'$ belongs to a terminal region marked \texttt{OPEN} whose certified outer pose enclosure, after an admissible $D_4$ coordinate-frame transformation preserving $L$, passes one of the three endpoint guards of Section~\ref{sec:guards} (the wall-chord guard, the two-face guard, or the perpendicular-probe guard). By Section~\ref{sec:guards}, the true side length $L$ satisfies
\[
2 \le \sqrt{(L - 3)_+^2 + (L - 4)_+^2}.
\]
When $L \le 4$, the right-hand side is at most $1 < 2$, which is impossible. When $L > 4$, squaring both sides yields $2L^2 - 14L + 21 \ge 0$. The two roots of $2L^2 - 14L + 21 = 0$ are $(7 - \sqrt{7})/2 < 4$ and $(7 + \sqrt{7})/2 = H$, so $L > 4$ forces $L \ge H$. Since $\mathcal{P}$ was arbitrary, $s(18) \ge H$, and therefore $s(18) = H$.
\end{proof}

\subsection{Reproducibility and replay}

The certificate for Theorem~\ref{thm:s18}, verifier source files, and finite case tables are publicly archived~\cite{Mira}. Replaying the entire proof requires Python~3.10 or later (standard library only, with assertions enabled) and a C++17 compiler (\texttt{g++}) supporting 128-bit integers (\texttt{\_\_int128}). From the replay directory, running \texttt{sha256sum -c SHA256SUMS} checks the files listed in the manifest, and running \texttt{python3 -S verify\_exact\_18.py --workers 4} verifies the main theorem.

The driver first checks the exact upper-bound placement in $\mathbb{Q}(\sqrt{7})$ and then verifies all seven lower-bound groups, consisting of the $181$ whole empty orbits and each of the six surviving orbits. All C++ geometry executables are compiled fresh inside temporary directories. The strict-stabbing property of the $21$-point rack, the $187$-orbit $D_4$ partition, every binary decision-tree cover, every contiguous slab partition, and every reflection-paired root are reconstructed directly from the rack specification and finite case tables. Each of the $428$ terminal regions is initialized fresh from bare rack enclosures, with no reading of cached discovery snapshots, saved intermediate domains, or prior run logs. Terminal results are collected in a fixed canonical order, producing deterministic SHA-256 output digests independent of the worker count. On the original reference machine~\cite{Mira}, a full replay with four workers completes in roughly twelve minutes.

The accompanying supplement adds the seven-tilt witness in Appendix~\ref{sec:seven}. From its \texttt{replay} directory, run
\begin{verbatim}
sha256sum -c EXTRA.sha256
python3 -S seven_tilt18.py
python3 -S check_paths.py
\end{verbatim}
The last command checks the mark assignments in Figure~\ref{fig:rack} and the angle-cut boundary calculation in Section~\ref{sec:final}.

\section{Comparison with the twenty-square optimum}

Joost de Winter gives a computer-assisted proof of $s(20)=5$ in version~2.1 of his paper dated 12 December 2026~\cite{Winter}. The upper bound is a four-by-five grid. The manuscript describes the lower bound as a candidate for review. On 15 December the Squares Project reported independent confirmation by reimplementation~\cite{Twenty}. We summarize the techniques here. Our proof of Theorem~\ref{thm:s18} uses none of these computations.

\subsection{Why the single rack runs out of room}

Rescaling our $21$ marks to $L = 4.99$ already fails. These marks are the orbits under the symmetry group of $[0, 2000]^2$ of $(390, 390)$, $(617, 617)$, $(797, 359)$, $(1000, 716)$, and $(1000, 1000)$. Scaled by $4.99/2000$ onto $[0, 4.99]^2$, they miss the axis-aligned unit square $S = [0.98, 1.98] \times [0, 1] \subset [0, 4.99]^2$. Every mark $(a, b)$ with $b \ge 617$ maps to height at least $617 \cdot 4.99 / 2000 = 1.539415 > 1$. Only $(390, 390)$, $(1610, 390)$, $(797, 359)$, and $(1203, 359)$ have $b < 617$, and their rescaled first coordinates are $0.97305 < 0.98$, $4.01695 > 1.98$, $1.988515 > 1.98$, and $3.001485 > 1.98$.

There is a general obstruction to keeping the same positive margin. The $25$ unit grid cells in $[0,5]^2$ have disjoint interiors, so any set piercing every unit square in its interior needs at least $25$ points. Even just below five, no family of racks of at most $24$ marks can work with fixed erosion $0<\varepsilon<1$. For $4<L<5$, translate each rightmost cell to the left by $5-L$ and each top cell down by $5-L$, doing both at the top right. All cells now lie in the board. If $5-L<\varepsilon$, their concentric squares of side $1-\varepsilon$ remain pairwise disjoint, so again $25$ marks are necessary. The final inequality for eighteen also falls short, since at $L=5$ the available length $\sqrt{(L-3)^2+(L-4)^2}=\sqrt5$ exceeds two.

\subsection{How the twenty-square search saves work}

For $n = 20$, suppose twenty unit squares pack in a square of side $L < 5$. In Section~1 (\emph{Strict separation}) of \cite{Winter}, de Winter dilates the board and all twenty tiles by $5/L$ onto the fixed square $[0,5]^2$, then shrinks each tile about its new centre back to unit side. Every closed unit square now lies strictly inside its enlarged copy, supplying strictly positive clearance between every pair of tiles and from all four walls, with no numerical lower bound assumed on that clearance. This lets a mark on the boundary of a closed tile serve as its label. No other tile can claim it.

\paragraph{Two labels per tile.}
De Winter obtains closed covers in Section~2 (\emph{Point covers and orientations}) of \cite{Winter} by pairing two $22$-point covers on $[0,5]^2$, namely the marks of Bentz placed on rows $y \in \{0.9, 1.7, 2.5, 3.3, 4.1\}$ (with abscissae $1, 2, 3, 4$ on the first, third, and fifth rows and $0.5, 1.5, 2.5, 3.5, 4.5$ on the second and fourth) together with their quarter-turn $(x,y) \mapsto (5-y,x)$. Parameterizing tilt by $t = \tan(\theta/2)$ up to $5/12 > \sqrt{2} - 1$, his cover verifier splits into two regimes. Away from zero, on an interval $[l,h]$, midpoint-frame squares of half-side $1/(2(1+h-l))$ are checked in vertical strips against the outer centre board, matching our strip method. Near zero, on $[0,a]$, a uniform contraction would fail by the grid argument. Working instead in the moving tile frame, where each mark covers an axis-parallel unit box of centres, de Winter clears positive denominators and certifies the ordering of projected box edges across $[0,a]$ by checking nonnegative coefficients of $(1+w)^m p(aw/(1+w))$ for polynomials $p$ of degree at most $m$. Every open cell outside the union of closed boxes is then separated from the interior of the feasible centre board by an axis of one of the two rectangles. Assigning each tile its closest red mark and closest blue mark in its own rotated $\ell_\infty$ norm yields disjoint selections by positive clearance, reducing $\binom{22}{2}^2 = 53{,}361$ ordered mask pairs under the eight board isometries (which may exchange colors) to $6{,}787$ orbits and, after compatibility and augmenting-path matching checks, to $8{,}400$ bijections \cite[Section~3]{Winter}.

The extra label is useful when the two sets of possible centres intersect in a much smaller region. For each of the $\binom{22}{2}=231$ choices of a single colour, the computation can reuse the same polygons across many pairings. An edge between a red and a blue mark requires compatible centre regions and forced points. Fixing the edge and testing for a perfect matching on the remaining vertices can rule it out before the geometric search. De Winter reports that the $32$- and $64$-bin tests leave $594$ and $88$ assignments respectively. Further geometry leaves $47$ assignments covered by $62$ branches~\cite[pp.~1--5 and Sections~3--6]{Winter}. These counts measure pruning within that search. The two certificates have different starting domains and different units of work.

\paragraph{A contradiction on five tiles.}
The path argument in \cite[\emph{Why five squares can be enough}, \texttt{Paths.md}]{Winter} excludes branches using a chain of just five tiles crossing $[0,5]^2$ in two adjacent rows with one row change after tile $r \in \{1,2,3,4\}$. Applying a half-turn to the second part lets both arms run from their respective walls to the shared switch normal of slope $b$. The path lemma bounds how much transverse motion can save as the separating directions change. For example, write a tile's signed slope relative to its nearest axis as $z$ and take a separating normal $(1,t)$ with $|z|,|t|<1$. The full width in this direction is
\[
 h(z,t)=\frac{1+zt+|z-t|}{\sqrt{1+z^2}}.
\]
The absolute value accounts for a change of direction. Summing the supports along the two arms and deducting five unit lengths must give a strictly negative excess after transverse offsets are included. Under explicit bounds on those offsets and on both tile and separator slopes, de Winter removes reversals in the slope sequence and proves the excess is nonnegative~\cite[Path lemma and Removing reversals]{Winter}.

When one separating step is not forced, two orthogonal five-tile paths share that switch pair. For example, in the branch ending in \texttt{7d10633491d52df9} \cite[\emph{One concrete obstruction}]{Winter}, the quintuple $(0,2,7,12,16)$ excludes a nearly horizontal separating normal between tiles $0$ and $2$, while $(2,0,3,1,4)$ in transposed coordinates excludes a nearly vertical one. Here the two cases distinguish which component of the normal has larger absolute value. Either path works at a tie. Thus the two path tests together exhaust the choice of separator at a single pair. Four grid cases need coupled inequalities, and a corner case needs an estimate allowing large rotations~\cite[p.~1]{Winter}.

\subsection{Next barriers for larger packings}

The December 2026 Squares Project records~\cite{Frontier} distinguish verified bounds from reported proofs above $n=20$. At $n=27$, exact optimality $s(27)=5+\frac{1}{2}\sqrt{2}$ is verified by combining Frits G\"obel's 1979 diagonal-strip packing with a full replay of wlo2's $32$-mark proof following Michael Lingzhi Li, closing all $\binom{32}{5}=201{,}376$ vacancy sets via exclusions, projection trees, and a nine-square endpoint lemma. At $n=26$, Erich Friedman's 1997 packing certifies the upper bound $\frac{7+3\sqrt{2}}{2}$, and Li reports the corresponding $30$-mark lower bound across $13{,}755$ half-turn orbits, while the verified lower bound stands at $1113/200=5.565$ because larger boards were not replayed by the project and review issues remain open.

At $n=28$, local rigidity leaves a global question. David Ellsworth's 2025 packing has algebraic candidate side $L_*\approx 5.82444$ (a root of $s^6-24s^5+212s^4-812s^3+1025s^2+882s-1615=0$), with a nearby rational upper bound certified by Evan Daniel. The project reports independent checks of two results by Gold14526, the rectangle-measure lower bound $s(28)>35913/6250=5.74608$ and exact-algebraic simultaneous-motion local isolation of Ellsworth's packing at fixed side $L_*$. Local isolation rules out distinct packings in explicit neighbourhoods of the witness, leaving global optimality open across a gap of approximately $0.07836$ below $L_*$.

At $n=30$, the project records $23581/4000=5.89525<s(30)\le 6$, pairing the $6\times 6$ grid candidate side with Joost de Winter's rectangle-measure lower bound reusing David Park's field. With $m$ marks there are $\binom{m}{n}$ candidate occupied sets before symmetry. Each survivor still requires a geometric argument about $n$ independently rotating tiles. At $L=6$, a strict rack hitting every unit square interior in $[0,6]^2$ must meet all $36$ disjoint open unit cells, forcing $m\ge 36$ and at least $\binom{36}{6}=1{,}947{,}792$ vacancy sets before symmetry. De Winter's approach at side five differs from a strict rack, and whether an endpoint method can close the $0.10475$ gap remains open.

\appendix
\section{A seven-tilt optimum}\label{sec:seven}
\begin{lemma}
Table~\ref{tab:seven} (Figure~\ref{fig:seven}), with $H=(7+r)/2$, $r=\sqrt{7}$, and the same star convention as our six-tilt packing, defines a valid packing of $18$ unit squares in $[0,H]^2$ with unique nearest marks in orbit $137$.
\end{lemma}

\begin{proof}
All coordinates lie in $\mathbb{Q}(r)$, where exact arithmetic reduces inequalities to integer signs. Set $B_i=\{e_1,e_2\}$ for the eleven unstarred squares and $B_i=\{u,Ju\}$ for the seven starred squares, where $u=((1+r)/4,(r-1)/4)$ satisfies $u\cdot u=1$. Write $w_i(a)=\frac{1}{2}\sum_{v\in B_i}|v\cdot a|$. A finite exact loop verifies $w_i(a)\le a\cdot z_i\le H-w_i(a)$ for all $18$ centres $z_i$ and $a\in\{e_1,e_2\}$ ($72$ wall checks), verifies $|a\cdot(z_i-z_j)|\ge w_i(a)+w_j(a)$ for some $a\in B_i\cup B_j$ on every unordered pair $\{i,j\}$ ($153$ pair checks), and confirms that $\max_{a\in B_i}|a\cdot(z_i-m)|$ over all $21$ marks has a unique minimum below $1/2$ at the listed mark of square $i$. Lemma~\ref{lem:proj} yields validity, and the $18$ occupied marks form representative $137$.
\end{proof}

Thus both orbits $137$ and $53$ contain packings at equality. Any isometry of $[0,H]^2$ preserves the number of axial squares, so our six- and seven-tilt packings are noncongruent together with the container. We do not classify all optimal packings.

\clearpage
\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.85,every node/.style={font=\small\sffamily}]
\draw[draw=ink,fill=blueprint!29] (0.9114378,2.1580613) -- (0.0000000,1.7466235) -- (0.4114378,0.8351856) -- (1.3228757,1.2466235) -- cycle; \node at (0.661438,1.496623) {0};
\draw[draw=ink,fill=ink!5] (1.0000000,3.8228757) -- (0.0000000,3.8228757) -- (0.0000000,2.8228757) -- (1.0000000,2.8228757) -- cycle; \node at (0.500000,3.322876) {1};
\draw[draw=ink,fill=ink!5] (1.7765429,1.0000000) -- (0.7765429,1.0000000) -- (0.7765429,0.0000000) -- (1.7765429,0.0000000) -- cycle; \node at (1.276543,0.500000) {2};
\draw[draw=ink,fill=ink!5] (1.0000000,4.8228757) -- (0.0000000,4.8228757) -- (0.0000000,3.8228757) -- (1.0000000,3.8228757) -- cycle; \node at (0.500000,4.322876) {3};
\draw[draw=ink,fill=blueprint!29] (1.5885622,3.0885622) -- (0.6771243,2.6771243) -- (1.0885622,1.7656865) -- (2.0000000,2.1771243) -- cycle; \node at (1.338562,2.427124) {6};
\draw[draw=ink,fill=ink!5] (2.8228757,1.0000000) -- (1.8228757,1.0000000) -- (1.8228757,0.0000000) -- (2.8228757,0.0000000) -- cycle; \node at (2.322876,0.500000) {7};
\draw[draw=ink,fill=ink!5] (2.0000000,4.8228757) -- (1.0000000,4.8228757) -- (1.0000000,3.8228757) -- (2.0000000,3.8228757) -- cycle; \node at (1.500000,4.322876) {8};
\draw[draw=ink,fill=blueprint!29] (2.2843862,2.3055009) -- (1.3729483,1.8940630) -- (1.7843862,0.9826252) -- (2.6958240,1.3940630) -- cycle; \node at (2.034386,1.644063) {9};
\draw[draw=ink,fill=blueprint!29] (2.2942811,3.9557189) -- (1.3828433,3.5442811) -- (1.7942811,2.6328433) -- (2.7057189,3.0442811) -- cycle; \node at (2.044281,3.294281) {11};
\draw[draw=ink,fill=ink!5] (3.8228757,1.0000000) -- (2.8228757,1.0000000) -- (2.8228757,0.0000000) -- (3.8228757,0.0000000) -- cycle; \node at (3.322876,0.500000) {12};
\draw[draw=ink,fill=blueprint!29] (3.0000000,4.8228757) -- (2.0885622,4.4114378) -- (2.5000000,3.5000000) -- (3.4114378,3.9114378) -- cycle; \node at (2.750000,4.161438) {13};
\draw[draw=ink,fill=blueprint!29] (2.9901051,3.1726576) -- (2.0786672,2.7612198) -- (2.4901051,1.8497820) -- (3.4015429,2.2612198) -- cycle; \node at (2.740105,2.511220) {14};
\draw[draw=ink,fill=ink!5] (3.8228757,2.0000000) -- (2.8228757,2.0000000) -- (2.8228757,1.0000000) -- (3.8228757,1.0000000) -- cycle; \node at (3.322876,1.500000) {15};
\draw[draw=ink,fill=blueprint!29] (3.6959200,4.0398577) -- (2.7844822,3.6284199) -- (3.1959200,2.7169820) -- (4.1073578,3.1284199) -- cycle; \node at (3.445920,3.378420) {16};
\draw[draw=ink,fill=ink!5] (4.8228757,1.0000000) -- (3.8228757,1.0000000) -- (3.8228757,0.0000000) -- (4.8228757,0.0000000) -- cycle; \node at (4.322876,0.500000) {17};
\draw[draw=ink,fill=ink!5] (4.8227800,4.8228757) -- (3.8227800,4.8228757) -- (3.8227800,3.8228757) -- (4.8227800,3.8228757) -- cycle; \node at (4.322780,4.322876) {18};
\draw[draw=ink,fill=ink!5] (4.8228757,2.0000000) -- (3.8228757,2.0000000) -- (3.8228757,1.0000000) -- (4.8228757,1.0000000) -- cycle; \node at (4.322876,1.500000) {19};
\draw[draw=ink,fill=ink!5] (4.8228757,3.0000000) -- (3.8228757,3.0000000) -- (3.8228757,2.0000000) -- (4.8228757,2.0000000) -- cycle; \node at (4.322876,2.500000) {20};
\draw[ink,thick] (0,0) rectangle (4.82287566,4.82287566);
\end{tikzpicture}
\caption{An optimal packing with seven tilted tiles (blue). Labels give the nearest marks.}\label{fig:seven}
\end{figure}
\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
Tile & $x$ & $y$ & Tile & $x$ & $y$\\\midrule
$0^*$ & $r/4$ & $(55-14r)/12$ & 12 & $(4+r)/2$ & $1/2$\\
1 & $1/2$ & $(4+r)/2$ & $13^*$ & $11/4$ & $(14+r)/4$\\
2 & $(-22+17r)/18$ & $1/2$ & $14^*$ & $(65+50r)/72$ & $(10+19r)/24$\\
3 & $1/2$ & $(6+r)/2$ & 15 & $(4+r)/2$ & $3/2$\\
$6^*$ & $(8-r)/4$ & $(15-2r)/4$ & $16^*$ & $21537/6250$ & $(31841-4054r)/6250$\\
7 & $(2+r)/2$ & $1/2$ & 17 & $(6+r)/2$ & $1/2$\\
8 & $3/2$ & $(6+r)/2$ & 18 & $216139/50000$ & $(6+r)/2$\\
$9^*$ & $(38+41r)/72$ & $(13+10r)/24$ & 19 & $(6+r)/2$ & $3/2$\\
$11^*$ & $(19-r)/8$ & $(29-r)/8$ & 20 & $(6+r)/2$ & $5/2$\\
\bottomrule\end{tabular}
\caption{Centres with $r=\sqrt7$. A star marks a tilted tile. The origin is the lower left corner.}\label{tab:seven}
\end{table}

\clearpage
\section*{Acknowledgments}
Mira directed the research. OpenAI's GPT-6.2 Astra developed the computer-assisted lower bound and the six- and seven-tilt constructions. A separate OpenAI model reviewed the argument and replayed the certificate. Google's Gemini 4 Neon High wrote the manuscript from the research materials and technical notes. OpenAI Codex agents prepared notes, checked the mathematics and sources, replayed the certificate and edited the manuscript.


\begin{thebibliography}{10}\raggedright
\bibitem{Bystrov}
V.~Bystrov, \emph{Optimal Packing of 18 Unit Squares in a Square: A Complete Lean Formalization}, aiXiv 2612.04117 (13 December 2026), abstract and introduction.
\url{https://aixiv.online/abs/2612.04117}.
\bibitem{Mira}
Mira, \emph{The smallest square that holds 18 unit squares} (November 2026).
\href{https://github.com/Mira-Cult/math/tree/78bec6aacebf304d942a9225e16c2f18165778ff/notes/geometry/unit-square-packing-18}{Original release, 20 November UTC}. Proof, verification notes and replay package, including the case map in
\texttt{replay/README.md}.
\href{https://github.com/Mira-Cult/math/tree/7f4b795ce07c9d5318fa052b767281559d46b321/notes/geometry/unit-square-packing-18}{GitHub archive, revision \texttt{7f4b795c}}.
\bibitem{Friedman}
E.~Friedman, \emph{Packing unit squares in squares: A survey and new
results}, Electron. J. Combin., Dynamic Survey 7 (2009), Figs.~7
and~34, Tables~1 and~2, and references [6] and [8].
\url{https://erich-friedman.github.io/papers/squares/squares.html}.

\bibitem{Eighteen}
The Squares Project, \emph{Case $s(18)$}, lower-bound history,
entries T-019, T-027--030, T-045, T-102, T-374 and T-383.
\url{https://github.com/jlevy/squares/blob/1c4de7575c94e742b00987fd520b6d0f168201d4/packing/frontier/n-018.md}.

\bibitem{Hosono}
H.~Hosono, \emph{Lower bounds for packing unit squares},
certificates \texttt{rect\_n18\_L4695} and \texttt{mixed\_n18\_L4705}
(2026).
\url{https://github.com/wand125/square-packing-bounds}.

\bibitem{WinterBounds}
J.~de Winter, \emph{Additional certified lower bounds for packing unit
squares}, 155-count supplement, 19 November 2026.
\url{https://github.com/jlevy/squares/issues/1042#issuecomment-7022143149}.

\bibitem{Winter}
J.~de Winter, \emph{Can twenty unit squares fit below side five?}
Candidate computer-assisted proof and replay files, 12 December 2026.
\url{https://github.com/JoostdeWinter/square-packing/tree/main/s20_proof}.

\bibitem{Twenty}
The Squares Project, \emph{Case $s(20)$}, T-397, review and independent
reimplementation, 13--15 December 2026.
\url{https://github.com/jlevy/squares/blob/1c4de7575c94e742b00987fd520b6d0f168201d4/packing/frontier/n-020.md}.
\bibitem{Frontier}
The Squares Project, \emph{Square packing case records},
\href{https://github.com/jlevy/squares/tree/1c4de7575c94e742b00987fd520b6d0f168201d4/packing/frontier}{revision \texttt{1c4de757}}.
See cases 26 (T-384, T-391), 27 (T-367), 28 (T-422, T-423) and 30 (T-403).

\end{thebibliography}
\end{document}